\documentclass[11pt,reqno]{amsart}
\PassOptionsToPackage{expansion=false}{microtype}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,microtype,xcolor}
\usepackage[a4paper,textwidth=157mm,textheight=239mm,centering,headheight=14pt]{geometry}
\usepackage[colorlinks,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\hypersetup{pdftitle={Point evaluation and concentration in Paley-Wiener spaces},pdfauthor={Yihan Zhu}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\HH}{\mathbb H}
\newcommand{\E}{\mathbb E}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\PW}{\mathrm{PW}}
\newcommand{\ph}{\varphi_p}
\newcommand{\eps}{\varepsilon}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\sinc}{\operatorname{sinc}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\T}{\mathcal T}
\newcommand{\A}{\mathcal A}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\allowdisplaybreaks[2]
\begin{document}
\title[Point evaluation and concentration]{Point evaluation and concentration\\ in Paley--Wiener spaces}
\author{Yihan Zhu}
\date{1 January 2027}
\begin{abstract}
How much of the $p$th power of a bandlimited function can lie on a
set of length $s$? For fixed $p>0$ we determine the cubic correction
to the point-evaluation bound as $s\downarrow0$. The coefficient is
a sum over the zeros of the point-evaluation extremal. A prescribed
symmetric difference from the interval centered at a maximum gives
an explicit additional loss. We also determine the logarithmic and
constant terms in the large-$p$ displacement of every fixed positive
zero. As $p\downarrow0$, a normalized conformal map gives the scaled
zero locations and the limiting spacing, including the right derivative
at the junction of the boundary arcs. In particular the least positive
zero tends to $1/2$ from above at infinity, and its product with $p$
has a strictly positive limit at zero. These are the two assertions
of Conjecture~9.10 of Brevig, Chirre, Ortega-Cerd\`a and Seip.
At $p=1$ and half mass we prove a sharp square-root stability
estimate for the function and the set under a common translation.
\end{abstract}
\maketitle

\section{The concentration profile and its two scales}
A function of bounded bandwidth cannot concentrate all its mass on a short
set. Point evaluation gives an immediate upper bound proportional to the
length. The loss in this bound measures the curvature at the top of the
extremal. That curvature connects a concentration problem in which the set
can move to a problem in which the observation point is fixed.

For $p=2$, the point-evaluation extremal $\sin(\pi z)/(\pi z)$ gives
$s-\pi^2s^3/36+o(s^3)$ for the optimal concentration. For general
$p$ the cubic term depends on the full sequence of zeros.

Throughout, $\PW^p$ consists of entire functions of exponential type at
most $\pi$ whose restrictions to $\R$ belong to $L^p(\R)$, $0<p<\infty$.
Put $I_s=[-s/2,s/2]$ and
\[
 M_p=\inf_{f\in\PW^p,\ f(0)=1}\int_{\R}|f|^p,\quad C_p=M_p^{-1},
 \qquad
 \A_p(s)=\sup_{\substack{f\in\PW^p,\ \int|f|^p=1\\ E\subset\R,\ |E|=s}}
            \int_E |f|^p .
\]
Sets are Lebesgue measurable, modulo null sets. Functions may be complex.
At type $\sigma>0$ the same profile is $\A_p(\sigma s/\pi)$, by dilation.
Let $\ph$ be the normalized minimizer for $M_p$. By \cite{BCOS,ORS},
it is unique, real and even, with simple real zeros $\pm\tau_n(p)$,
$0<\tau_1<\tau_2<\cdots$. In particular, \cite[(4.1)]{ORS} gives
\begin{equation}\label{prod}
 \ph(z)=\prod_{n\ge1}\left(1-\frac{z^2}{\tau_n(p)^2}\right).
\end{equation}

\begin{theorem}[Short sets]\label{short}
For each fixed $0<p<\infty$, as $s\downarrow0$,
\begin{equation}\label{cubic}
 \A_p(s)= C_p s\big(1-\kappa_p s^2+o_p(s^2)\big),\qquad
 \kappa_p=-\frac{p\ph''(0)}{24}
          =\frac p{12}\sum_{n\ge1}\tau_n(p)^{-2}.
\end{equation}
Suppose $f_s\in\PW^p$, $\int|f_s|^p=1$, $|E_s|=s$ and
$\A_p(s)-\int_{E_s}|f_s|^p=o(s^3)$. There exist translations taking a maximum of
$|f_s|$ to zero and phases making its value there positive such that
the resulting functions converge to
$C_p^{1/p}\ph$ in $L^p$ and locally uniformly in $\C$. Writing $a_s$ for the chosen maximum point,
$|(E_s-a_s)\triangle I_s|=o(s)$.
\end{theorem}

In \eqref{cubic} we fix $p$ before taking $s\downarrow0$. The next two results
determine how its coefficients behave as the exponent varies. Write
\[
 B_p=\sqrt{2/(\pi p)},\quad L=\log p,\quad
 b_j=\frac{2}{\pi^2j^2},\quad c_j=\log(\pi^2j^2),\quad
 S=\sum_{j\ge1} b_j c_j,\quad K=\frac1{12}+S .
\]
For a continuous even function $H$ on $\R/\Z$ with $H(0)=0$ and
cosine coefficients $O(j^{-2})$, use the convention
\begin{equation}\label{functional}
 H(s)=\sum_{j\ge1} a_j(H)(1-\cos 2\pi js),\qquad
 \T(H)=\sum_{j\ge1}a_j(H)c_j .
\end{equation}
Here $a_j(H)=-2\int_0^1 H(s)\cos(2\pi js)\dd s$.
Both series converge absolutely. In particular $\sum a_j(H)=\int_0^1 H$.

\begin{theorem}[Large exponents]\label{large}
As $p\to\infty$,
\begin{align}
 M_p/B_p&=1+\frac{L/3+K}{p}+o(p^{-1}),&
 B_p C_p&=1-\frac{L/3+K}{p}+o(p^{-1}),\label{mass}\\
 \kappa_p&=\frac{\pi^2p}{24}-\frac{\pi^2 L}{36}
                   -\frac{\pi^2 S}{12}+o(1).\label{curve}
\end{align}
For each fixed $n\ge1$, let $H_n(s)=\sin((2n-1)\pi s)$ on $[0,1]$,
extended periodically. Then
\begin{equation}\label{fixed}
 \tau_n(p)=n-\frac12+\frac{2L}{(2n-1)\pi^2p}
                   +\frac{\T(H_n)}{\pi p}+o_n(p^{-1}).
\end{equation}
\end{theorem}

\begin{theorem}[Small exponents]\label{small}
The limit $m_0=\lim_{p\downarrow0}pM_p$ exists and belongs to
$(0,\infty)$ \cite[Theorem 1.3]{BCOS}. There is a continuous, positive, strictly
increasing function $T$ on $[0,\infty)$, defined by \eqref{limitmap},
such that for every $A>0$,
\begin{equation}\label{grid}
 \sup_{1\le n\le A/p}|p\tau_n(p)-T(pn)|\longrightarrow0
 \quad(p\downarrow0).
\end{equation}
Consequently $C_p\sim p/m_0$ and
$\displaystyle\lim_{p\downarrow0}\kappa_p/p^2
=\frac1{12}\int_0^\infty T(t)^{-2}\dd t$.
In particular $p\tau_n(p)\to T(0)>0$ for every fixed $n$.
\end{theorem}

We next fix the length and allow both the function and the set to vary.
Write $I=I_1$ and define, with removable values understood,
\begin{equation}\label{explicit}
 F_0(x)=\frac{-\cos\pi x}{\pi(x^2-1/4)},\qquad
 J_0=\int_I F_0,\qquad F_*=F_0/(2J_0).
\end{equation}
\begin{theorem}[$L^1$ stability]\label{stability}
For every $s>0$ there is a unique $L^1$-normalized optimizer
$F_s^\circ$ for $I_s$ that is positive there. For $f\in\PW^1$, $\|f\|_1=1$ and $|E|=s$, set
$\delta=\A_1(s)-\int_E|f|$. Then, for each fixed $s$,
\[
 \inf_{a\in\R,\ |u|=1}
 \left(\|f-uF_s^\circ(\cdot-a)\|_1+|E\triangle(I_s+a)|\right)\to0
 \quad\text{as }\delta\to0.
\]
At $s=1$, $\A_1(1)=1/2$, $F_1^\circ=F_*$, and some common $a,u$ satisfy
\begin{equation}\label{sq}
 \|f-uF_*(\cdot-a)\|_1+\|f-uF_*(\cdot-a)\|_2+
 |E\triangle(I+a)|\le C\sqrt\delta .
\end{equation}
For real functions one may take $u=\pm1$. The exponent $1/2$ cannot
be increased, even for the function distance in $L^1$ alone.
\end{theorem}

\subsection*{Relation to earlier work}
Brevig, Chirre, Ortega-Cerd\`a and Seip \cite[Theorems 1.2 and 1.3]{BCOS}
determined the order of the large-$p$ correction and proved existence
of $m_0$. Their Conjecture~9.10 asks for $\tau_1\to1/2$ at infinity
and a positive limit of $p\tau_1$ at zero. Theorems~\ref{large} and
\ref{small} give both assertions. Section~\ref{smallsec} also gives
a direct proof of the first-zero limits that does not require the
two-term expansion at infinity. The expansions in \cite{BOS,ORS}
take the index to infinity at fixed exponent. Neither an estimate
uniform in $p$ nor an interchange of those limits is implicit here.
We use two results of Ortega-Cerd\`a, Radchenko and Seip, the positive
Fourier representation for $p>2$ and the conformal description of the
zero set. Their discussion after (1.9) explicitly sets aside the exponent
limits. Related problems include the weighted Fourier energies in
\cite{V} and the periodic and off-axis bounds in \cite{PTZ}.

For concentration, Malykhin and Ryutin \cite[Theorem 2]{MR} obtained
the half-mass value and extremal. Abreu and Speckbacher \cite{AS}
proved interval optimality in $L^2$, and Zelent \cite{Z} proved
quantitative stability there. Areshidze \cite{A} treated $L^1$ on the
circle. Gorbachev and Tikhonov \cite[Theorems 4.1 and $4.1'$]{GT}
announced real-line interval optimality and uniqueness for all finite
positive exponents, deferring the proofs. We give the $p=1$ argument
needed here, crediting the earlier interval results and the relative
translation method of \cite{AS,A,GT}. In our normalization,
\cite[Corollary 4.3]{GT} already gives $\A_p(s)=C_ps+O_p(s^3)$.
We identify the cubic coefficient, compute how it changes under a
set constraint, and treat stability for arbitrary pairs. Our proofs
do not require the announced real-line result.
\section{Compactness and the short-set expansion}\label{compact}

Fix $p>0$ and write $U_f(x)=|f(x)|^p$ and $m(f)=\int_\R U_f$.
In this section a normalized function has $m(f)=1$, whereas
$\ph$ is normalized by $\ph(0)=1$. For $b>0$ the dilation
\[
 (f,E)\longmapsto \big(b^{1/p}f(b\,\cdot),\,b^{-1}E\big)
\]
preserves both $m(f)$ and $\int_E U_f$. It multiplies the type bound
by $b$ and divides the length by $b$. Its inverse uses $1/b$, so taking
$b=\pi/\sigma$ proves the assertion about bandwidth $\sigma>0$.

Translation and normalization at any point where $f$ is nonzero give
\[
 U_f(x)\le C_p m(f),\qquad
 \int_E U_f\le \A_p(|E|)m(f) \quad (|E|<\infty).
\]
By the Bernstein space bound \cite{Levin}, a normalized function
satisfies $|f(x+iy)|\le C_p^{1/p}e^{\pi|y|}$. By Montel's theorem
every sequence of normalized functions has a locally uniformly convergent
subsequence. Its limit is entire of type at most $\pi$ and has mass
at most one by Fatou's lemma. These conclusions also hold after
arbitrary real translations and multiplications by constants of
modulus one. Cauchy's estimate on unit disks gives a derivative bound
on $\R$, so integrability of $U_f$ implies $f(x)\to0$ as $|x|\to\infty$.

\begin{lemma}\label{split}
For each $p>0$, the function $\A_p$ is strictly increasing on
$[0,\infty)$ and Lipschitz with constant $C_p$. It vanishes at zero
and tends to one at infinity. At each fixed $s>0$, every maximizing
sequence of pairs has, after common translations of the functions and
sets, a subsequence converging to an optimizing pair $(f,B)$. The
translated functions converge in $L^p$ and locally uniformly in $\C$,
and the translated sets satisfy $|E_j\triangle B|\to0$.
\end{lemma}

\begin{proof}
We first describe the best set for one nonzero $f\in\PW^p$.
Every level of $U_f$ is null. Indeed, the entire function
$f(z)\overline{f(\bar z)}$ restricts to $|f|^2$ and is nonconstant
by integrability. Thus $c\mapsto|\{U_f>c\}|$ is continuous for $c>0$,
by dominated convergence on $\{U_f>c/2\}$. Its limits at zero and
infinity are infinity and zero, respectively. Choose $c>0$ so that
$B=\{U_f>c\}$ has length $s$. For any $E$ of the same length,
\[
 \int_B U_f-\int_E U_f=\int_{E\triangle B}|U_f-c|
 \ge \eta\bigl(|E\triangle B|-|\{|U_f-c|<\eta\}|\bigr).
\]
For $0<\eta<c/2$ the band on the right has finite measure, which
decreases to zero with $\eta$. Thus $B$ is the unique best set up to
null sets, and every sequence of sets approaching its integral
converges to $B$ in symmetric difference.

Now take a maximizing sequence $(f_j,E_j)$ for
$\alpha=\A_p(s)>0$. Positivity follows by testing a normalized
multiple of $\ph$ on $I_s$. Translate each pair so that
$U_{f_j}(0)\ge (2s)^{-1}\int_{E_j} U_{f_j}$, which is possible by
averaging. On a subsequence $f_j\to f$ locally uniformly, where
$U_f(0)\ge\alpha/(2s)$ and $0<m=m(f)\le1$. Put $h_j=f_j-f$.
We use the following form of the Br\'ezis--Lieb splitting \cite{BL},
valid for all $p>0$,
\[
 \int_\R |U_{f_j}-U_{h_j}-U_f|\longrightarrow0 .
\]
Indeed, given $\eps>0$, there is a finite $K$ such that for $z,w\in\C$,
\[
 \bigl||z|^p-|z-w|^p-|w|^p\bigr|
 \le\eps |z|^p+K|w|^p .
\]
When $|w|<\delta|z|$, use continuity of $t^p$ at one with
$t=|z-w|/|z|$. Otherwise $|z|$ and $|z-w|$ are at most
$(1+\delta^{-1})|w|$. With $z=f_j(x)$ and $w=f(x)$ the positive
part of the left side minus $\eps U_{f_j}$ tends pointwise to zero
and is dominated by $K U_f$. Integrating and letting $\eps$ tend
to zero proves the splitting.

It follows that $m(h_j)\to1-m$. Applying the profile bound to $h_j$
on the \emph{same} set $E_j$ gives
\begin{equation}\label{splitineq}
 \alpha m=\alpha-\alpha(1-m)
 \le\liminf_j\int_{E_j} U_f
 \le\limsup_j\int_{E_j} U_f\le\alpha m .
\end{equation}
The best set $B$ for $f$ of length $s$ therefore captures $\alpha m$,
and $|E_j\triangle B|\to0$. Eventually $U_{h_j}\le2C_p$ everywhere,
so
\[
 \int_{E_j}U_{h_j}\le\int_B U_{h_j}+2C_p|E_j\triangle B|\longrightarrow0
\]
by dominated convergence on $B$. Splitting on $E_j$ now gives
$\alpha=\alpha m$. Hence $m=1$, $m(h_j)\to0$, and $(f,B)$ is optimal.

Finally, for $0<s<t$ take an optimizer at length $s$ and enlarge its
superlevel set to the superlevel set of length $t$. The two sets
are nested, and the added mass is at least $c_t(t-s)$, where $c_t>0$
is the new level. Conversely, trimming an optimizer at length $t$
to its superlevel set of length $s$ loses at most $C_p(t-s)$.
The same bounds at $s=0$ follow from positivity and point evaluation.
The limit at infinity follows by testing any fixed normalized function
on $I_t$ and using $\A_p(t)\le1$.
\end{proof}

In particular, given $s,\eps>0$, there is a $\delta>0$ such that
every admissible pair with $\A_p(s)-\int_E U_f<\delta$ admits
$a\in\R$ and an optimizing pair $(g,B)$ satisfying
\[
 m(f(\cdot+a)-g)<\eps,\qquad |(E-a)\triangle B|<\eps .
\]
Otherwise choosing counterexamples with deficits tending to zero
would contradict Lemma~\ref{split}.

\begin{proof}[Proof of Theorem~\ref{short}]
Put $g=C_p^{1/p}\ph$ and $V=U_g$. Then $m(g)=1$ and $V(0)=C_p$.
We first compute the curvature at this maximum. Write $\tau_n=\tau_n(p)$.
Dividing $\ph$ by $\prod_{k=1}^n(1-z/\tau_k)$ gives an entire function
equal to one at zero. On $|z|=3\tau_n$ its modulus is at most
$2^{-n}e^{3\pi\tau_n}$, since $|\ph|\le1$ on $\R$. The maximum
principle gives $n\log 2\le3\pi\tau_n$, so
$Q=\sum_{n\ge1}\tau_n^{-2}$ is finite and positive. Thus the product
in \eqref{prod} converges locally uniformly in $\C$, and its identity
on $\R$ suffices by analytic continuation. For any finite list
$0\le u_k\le1$ and $S=\sum u_k$, induction gives
\[
 S-S^2\le1-\prod_k(1-u_k)\le S .
\]
Apply this to $u_k=x^2/\tau_k^2$ for $|x|\le\tau_1/2$ and pass to the
limit in \eqref{prod}. We obtain
$x^2 Q-x^4 Q^2\le1-\ph(x)\le x^2 Q$. Taylor expansion at zero gives
\[
 \ph''(0)=-2Q,\qquad V''(0)=-2a,\qquad
 a=C_p pQ=12 C_p\kappa_p .
\]

We next show that a value close to $C_p$ determines the density in
a whole neighborhood of the point. Let $f_j$ be normalized and suppose
$U_{f_j}(x_j)\to C_p$. Translate $x_j$ to zero and multiply by a phase
making the value there positive. Every subsequential normal limit $F$
satisfies $F(0)=C_p^{1/p}$ and $m(F)\le1$. Thus $F/F(0)$ attains
$M_p$ and uniqueness gives $F=g$. The entire sequence converges to
$g$ locally uniformly. In particular, for each $L,\eta>0$ there is
$\delta>0$ such that for every normalized $f$,
\[
 U_f(y)>C_p-\delta
 \quad\Longrightarrow\quad
 \sup_{|t|\le L}|U_f(y+t)-V(t)|<\eta .
\]
On a smaller fixed interval about zero, the translated densities also
converge in $C^2$. Indeed $g$ is bounded away from zero there,
the entire derivatives converge by Cauchy's formula, and
$z\mapsto|z|^p$ is smooth off zero.

We claim that, given $\rho>0$, all points of a normalized function
where $U_f>C_p-\delta$ lie within distance $\rho$ of each other if
$\delta$ is sufficiently small. Choose $L>0$ with
$\int_{-L}^L V>3/4$, an integer $N>2L/\rho$, and $\eta>0$ such that
$2L(2N+1)\eta<1/4$. Use the preceding comparison on
$|t|\le(2N+1)L$. If $y$ and $y+d$ are two such points, the intervals
of radius $L$ centered there each carry mass greater than $1/2$.
Thus $|d|\le2L$. Comparing both translates with $V$ gives
\[
 U_f(y+t+d)\ge U_f(y+t)-2\eta \qquad (|t|\le(2N+1)L).
\]
Iterating $N$ times from $|t|\le L$ shows that the interval of radius
$L$ about $y+Nd$ also carries more than half the mass. Hence
$N|d|\le2L$, proving the claim.

Fix $0<\eps<a$. By the $C^2$ convergence and continuity of $V''$ at
zero, we may choose $\rho,\delta>0$ so that every normalized $f$ with
a maximum of its modulus at zero and $U_f(0)>C_p-\delta$ satisfies
$|U_f''+2a|\le2\eps$ on $[-\rho,\rho]$. Otherwise a sequence with
$U_f(0)\to C_p$ would contradict that convergence on a sufficiently
small fixed interval. Decrease $\delta$ to ensure the preceding
separation property for this $\rho$. Choose $0<R\le\rho$ with
$(a-\eps)R^2\le\delta$ and put $w_R(x)=\min\{x^2,R^2\}$. We have
\[
 \begin{aligned}
 U_f(x)&\le C_p-(a-\eps)w_R(x) &&(x\in\R),\\
 V(x)&\ge C_p-(a+\eps)x^2 &&(|x|\le R).
 \end{aligned}
\]
The upper bound holds for every normalized $f$ centered at a maximum.
At points with $U_f(x)\le C_p-\delta$ it follows from the choice of
$R$. At the remaining points $|x|\le\rho$ and the derivative bound
applies, with $U_f'(0)=0$. The lower bound follows by applying the
other side of the derivative estimate to $g$. For an arbitrary
normalized $f$ the upper bound holds after translation. Indeed, if
there is a point $y$ above the indicated level, the maximum on
$[y-\rho,y+\rho]$ is global, and otherwise the bound holds everywhere.

For $0<s\le R$ and $|E|=s$ write $q=|E\setminus I_s|
=\tfrac12|E\triangle I_s|$. Since $w_R$ increases with $|x|$ up to
its constant part, a centered interval minimizes its integral at
any prescribed length. The intersection and union of $E$ and $I_s$
have lengths $s-q$ and $s+q$, both at most $2R$. Adding the corresponding
lower bounds and subtracting the integral on $I_s$ gives
\[
 \int_E w_R\ge\frac{(s-q)^3+(s+q)^3-s^3}{12}
 =\frac{s^3}{12}+\frac{sq^2}{2}.
\]
In particular, the upper comparison for translated functions and
the test $(g,I_s)$ yield
\[
 (a-\eps)\frac{s^3}{12}
 \le C_ps-\A_p(s)\le (a+\eps)\frac{s^3}{12}.
\]
This proves \eqref{cubic}.

For the pairs in the theorem, the captured mass divided by $s$ tends
to $C_p$. Thus for all small $s$ a maximum exists as above and its
$p$th power tends to $C_p$. After centering and phase correction
we have locally uniform convergence to $g$. To see strong convergence
directly, use
\[
 0\le \bigl[|f_s-g|^p-2^p(U_{f_s}-V)\bigr]_+
 \le 2^{p+1}V .
\]
Indeed $|f_s-g|\le2\max\{|f_s|,|g|\}$. The positive part tends
pointwise to zero, and its integral dominates $m(f_s-g)$ since
$\int_\R(U_{f_s}-V)=0$. Dominated convergence gives $m(f_s-g)\to0$.
For the translated sets the moment estimate gives
\[
 (a-\eps)\bigl(1+6(q/s)^2\bigr)\le a+o(1).
\]
Taking the upper limit and then letting $\eps\downarrow0$ gives
$q=o(s)$, as asserted.
\end{proof}

\begin{corollary}[Sharp cost of moving part of a short set]\label{displace}
For $0\le r\le1$, define $\A_p(s,r)$ by imposing on the supremum
for $\A_p(s)$ the additional constraints $|f(0)|=\|f\|_\infty$ and
$|E\triangle I_s|=2rs$. For fixed $p>0$, uniformly in $r$ as $s\downarrow0$,
\[
 \A_p(s,r)=C_p s\bigl(1-\kappa_p(1+6r^2)s^2+o_p(s^2)\bigr).
\]
\end{corollary}
\begin{proof}
At $q=rs$ the moment lower bound is attained by
\[
 E=I_{(1-r)s}\cup\bigl(I_{(1+r)s}\setminus I_s\bigr).
\]
Indeed its intersection and union with $I_s$ are the two centered
intervals used in the proof. Also $E\subset[-R,R]$ for $s\le R$.
Testing with $(g,E)$ and applying the upper comparison to every
admissible pair gives
\[
 (a-\eps)\frac{1+6r^2}{12}\le
 \frac{C_ps-\A_p(s,r)}{s^3}\le(a+\eps)\frac{1+6r^2}{12}.
\]
The choice of $R$ is independent of $r$.
\end{proof}

\subsection*{The Hilbert space case}
We record the quadrature argument fixing the normalization at $p=2$.
For $v\in\PW^1$ write $G(t)=\widehat v(t)=\int_\R v(x)e^{2\pi i tx}\dd x$.
This continuous function vanishes for $|t|\ge1/2$. Indeed, insert
$e^{-\eta x^2}$ in the integral and shift the line to height $y$ of
the sign of $t$. The Bernstein bound justifies the shift by making
the vertical sides tend to zero and bounds the integral by
\[
 \|v\|_\infty\sqrt{\pi/\eta}\,
 \exp\bigl(\eta y^2-(2\pi|t|-\pi)|y|\bigr).
\]
For $|t|>1/2$ take $|y|=(2\pi|t|-\pi)/(2\eta)$ and let
$\eta\downarrow0$. Continuity gives the endpoint assertion.

The samples $v(k+1/2)$ are absolutely summable. In fact $F_0$ from
\eqref{explicit} has type at most $\pi$, $F_0(0)=4/\pi$, and
$|F_0(x)|\ll(1+x^2)^{-1}$. Applying point evaluation at $2u$ to
$v(z/2)F_0(z/2-u)\in\PW^1$ gives
\[
 |v(u)|\ll\int_\R\frac{|v(x)|}{1+(x-u)^2}\dd x .
\]
The sum of the weights over $u\in\Z+1/2$ is bounded uniformly in $x$.
Extend $e^{-\pi i t}G(t)$ from $I$ by periodicity. Since both endpoint
values vanish, this extension is continuous. Fourier inversion gives
its coefficients
\[
 \int_I e^{-\pi i t}G(t)e^{-2\pi i kt}\dd t=v(k+1/2).
\]
The series thus converges absolutely to the extension. Adding its
values at $0$ and $1/2$ gives
\[
 \sum_{k\in\Z}(1+(-1)^k)v(k+1/2)=\int_\R v .
\]
For $f\in\PW^2$ use $v(x)=|f((x-1/2)/2)|^2$. Its entire extension
is given by $f(w)\overline{f(\bar w)}$ with $w=(z-1/2)/2$, so
$v\in\PW^1$. Only $k=2n$ contributes, with $v(2n+1/2)=|f(n)|^2$.
Since $\int_\R v=2\int_\R|f|^2$, this yields
\[
 \int_\R |f|^2=\sum_{n\in\Z}|f(n)|^2 .
\]
The term at zero bounds point evaluation, with equality for
$\sinc(\pi z)=\sin(\pi z)/(\pi z)$, which belongs to $\PW^2$ and
vanishes at every nonzero integer. Thus $M_2=C_2=1$, $\tau_n(2)=n$,
and $\kappa_2=\tfrac16\sum_{n\ge1}n^{-2}=\pi^2/36$. The coefficient
of $s^3$ in the constrained loss is $\pi^2(1+6r^2)/36$.

\subsection*{An iterated limit}
Combining Corollary~\ref{displace} with Theorem~\ref{small} gives,
uniformly for $0\le r\le1$,
\[
 \lim_{p\downarrow0}\lim_{s\downarrow0}
 \frac{C_ps-\A_p(s,r)}{p^3s^3}
 =\frac{1+6r^2}{12m_0}\int_0^\infty \frac{\dd t}{T(t)^2}.
\]
For each fixed $p$ the inner limit is
$(C_p/p)(\kappa_p/p^2)(1+6r^2)$. The factor $1+6r^2$ is bounded
by seven, so the outer convergence is uniform. This argument uses
the indicated order of limits.
\section{The cost of the integer peaks}\label{lowersec}

For $p>2$ the positive Fourier representation of
\cite[Theorem 1.3, (1.7) and Section 8]{ORS} gives a symmetric
probability measure $\mu_p$ on $I=[-1/2,1/2]$ such that
\begin{equation}\label{rep}
 \ph(z)=\int_I\cos(2\pi zt)\dd\mu_p(t).
\end{equation}
Indeed the positive angular-frequency density on $(0,\pi)$, divided
by $\pi$, has integral one by evaluation at zero. Push this law
forward under $\xi\mapsto\xi/(2\pi)$ and average with its reflection.
Compact support makes the integral entire, so the real-axis identity
suffices.

More generally let $f$ be such a cosine transform, with $Y$ of the
representing law. We allow the law to vary with $p$. Write
\[
 d=\tfrac12-|Y|,\qquad v=\E Y^2,\qquad
 D=\tfrac14-v=\E d(1-d),\qquad A_j=\E(1-\cos(2\pi jd)).
\]
Thus $D\le\E d\le 2D$. For the minimizer we also write $D_p=D$.
At the integer $j\ge1$ the signed height is
$h_j=(-1)^jf(j)=1-A_j$. Its deficit $x_j=pA_j$ will determine
how much mass lies near $j$. The absolutely convergent Fourier
series of $2s(1-s)$ on $[0,1]$ is $\sum_{j\ge1}b_j(1-\cos(2\pi js))$,
as follows by two integrations by parts. Averaging at $s=d$ gives
\begin{equation}\label{exact}
 2D=\sum_{j\ge1}b_j A_j,\qquad
 2pD=\sum_{j\ge1}b_jx_j,\qquad \sum_{j\ge1}b_j=\tfrac13 .
\end{equation}
The last equality follows by integrating the series on $[0,1]$.

\subsection{The leading mass and the spectral deficit}\label{large-leading}
Use $\sinc u=\sin(u)/u$ with $\sinc 0=1$. Take fixed $a,b>0$ with
$a+b=\pi$ and use $\cos(az)\sinc(bz)$ as a trial function. For any
$0<k<a^2/2$ there is a $\lambda\in(0,1)$ such that for $p\ge2$,
\[
 |\cos(ax)\sinc(bx)|^p\le e^{-kpx^2}
                 +\frac{2\lambda^{p-2}}{1+b^2x^2}.
\]
Near zero use $1-\cos(ax)=(ax)^2\sinc^2(ax/2)/2$ and continuity
of $\sinc$ at zero. Outside this neighborhood $|\sinc(bx)|\le\lambda$ by continuity, strict inequality
away from zero and decay at infinity. Retain two powers for integration, using
$|\sinc u|^2\le 2/(1+u^2)$.
This proves admissibility and gives $\limsup\sqrt p\,M_p\le\sqrt{\pi/k}$.
Let $k\uparrow a^2/2$ and then $a\uparrow\pi$.

If $v=\int t^2\dd\mu_p(t)\le v_0$ for a fixed $v_0>0$, then
$\ph(x)\ge1-2\pi^2v_0x^2$ and
\[
 \sqrt p\,M_p\ge\int_\R(1-2\pi^2v_0y^2/p)_+^p\dd y
 \longrightarrow (2\pi v_0)^{-1/2}
\]
by Gaussian domination. Taking $v_0=1/4$ proves $M_p/B_p\to1$.
Any smaller positive $v_0$ along a sequence tending to infinity
contradicts the upper bound. Thus $D_p\to0$.

For later use, comparing the integrands at $|Y|$ and $1/2$ gives
$|f(x)-\cos(\pi x)|\le4\pi |x|D$. Differentiation under the integral
is justified by bounded support. Since
$|\sin(2\pi x|Y|)-\sin(\pi x)|\le 2\pi|x|d$, for $|x|\le R$ we have
\[
 \max\{|f(x)-\cos(\pi x)|,\ |f'(x)+\pi\sin(\pi x)|\}
 \le A(R) D,\qquad A(R)=4\pi(1+\pi R+R).
\]

\subsection{Comparison with one cosine cell}
Put
\[
 U_p=\int_I\cos^p(\pi x)\dd x,\qquad R_p=U_p/B_p,\qquad
 \rho=p^{-1/4},\qquad g=\frac{1}{4\pi^2}.
\]
On $I$ the cosine lies between $(1-\pi^2x^2/2)_+$ and
$\exp(-\pi^2x^2/2)$, the upper bound following from $\tan y\ge y$
on $[0,\pi/2)$. Thus $R_p\le1$ and $R_p\to1$ by scaling
$x=y/\sqrt p$ and dominated convergence. To retain the next term,
integrate the derivative of $\sin(\pi x)\cos^{p+1}(\pi x)$ on $I$.
The Wallis recurrence $(p+2)U_{p+2}=(p+1)U_p$ gives
\[
 R_{p+2}^2-R_p^2=\frac{R_p^2}{p(p+2)}.
\]
Sum at $p,p+2,\ldots$ and bound each numerator between $R_p^2$
and $1$. The denominators give a telescoping sum of $1/(2p)$.
Consequently $R_p^2/2\le p(1-R_p^2)\le1/2$ and
$p(R_p-1)\to-1/4$.

We will often discard the part of a fixed cell $j+I$ with
$\rho\le|x-j|\le1/2$. If $\sqrt p\,D\to0$, then on this part
$|f(x)|\le1-g\rho^2$ eventually. Indeed the cosine loses at least
$2g\rho^2$ by $1-\cos u\ge 2u^2/\pi^2$ for $|u|\le\pi$, while
$A(|j|+1)D=o(\rho^2)$. The integral there is at most
$\exp(-g\sqrt p/2)=o(B_p/p)$.

\begin{lemma}[Central mass]\label{lap}
For $p>1$ one has $\int_I |f|^p\ge(1+2D)U_p$.
If $\sqrt p\,D\to0$, then
\begin{equation}\label{central}
 B_p^{-1}\int_I |f|^p=1+2D-\frac1{4p}+o(p^{-1}).
\end{equation}
\end{lemma}
\begin{proof}
For $0\le r\le1$ and $|y|\le\pi/2$, concavity of sine on
$[0,\pi/2]$ and $|\sin u|\le|u|$ give
\[
 \tfrac12(1-r^2)y\sin y
 \le \cos(ry)-\cos y=\int_r^1 y\sin(uy)\dd u
 \le\tfrac12(1-r^2)y^2 .
\]
Take $r=2|Y|$ and $y=\pi x$. Averaging gives
$\cos y+2D y\sin y\le f(x)\le\cos y+2Dy^2$ on $I$.
Apply the tangent inequality for the $p$th power at $\cos y$ and
use $\int_I x(\cos^p(\pi x))'\dd x=-U_p$ to obtain the lower bound.

For the upper bound fix $\eps>0$ and put $q=2D+\eps/p$. On
$|x|\le\rho$ we have, for all large $p$,
\[
 \cos((1-q)y)-\cos y
 \ge (q-q^2/2-qy^2/6)y^2\ge 2Dy^2 .
\]
The first inequality follows by integrating $\sin u\ge u-u^3/6$
from $(1-q)|y|$ to $|y|$. The second follows from
$p(q^2+q\rho^2)=o(1)$. This bounds the integral by
$U_p/(1-q)+o(B_p/p)$. Expand the denominator, use the Wallis
correction and let $\eps\downarrow0$.
\end{proof}

\begin{lemma}[Outer peaks]\label{peaks}
Suppose $f\in\PW^p$, $D\to0$ and $J=\lceil L^2\rceil$. Then
\begin{equation}\label{lower}
 p\left(B_p^{-1}\int_\R |f|^p-1\right)+\frac14
 \ge \sum_{j\ge1}b_j x_j+
      (1-\eta_p)\,2p\sum_{j=1}^J e^{-x_j}+o(1),
 \qquad \eta_p=o(1/L).
\end{equation}
If also $D=O(L/p)$ and $x_j-L\to r_j\in\R$ for a fixed $j\ge1$,
then
\begin{equation}\label{cell}
 \frac{p}{B_p}\int_{j+I}|f|^p\longrightarrow e^{-r_j}.
\end{equation}
\end{lemma}
\begin{proof}
For $a=h_j>0$ and $x\in I$, cosine addition gives
\[
 \frac{|f(j+ax)|+|f(j-ax)|}{2}
 \ge a+f(ax)-1\ge a\cos(\pi x).
\]
The first inequality follows by averaging $AB\ge A+B-1$ for
$A=(-1)^j\cos(2\pi jY)$ and $B=\cos(2\pi axY)$. The second uses
$f(ax)\ge\cos(\pi ax)$ and concavity of cosine on
$[-\pi/2,\pi/2]$. By convexity of the $p$th power and a change
of variables on $j+aI$ we get
$\int_{j+I}|f|^p\ge(h_j)_+^{p+1}U_p$. The extra power comes from
the Jacobian. The bound holds trivially for $h_j\le0$.

Uniformly for $x\ge0$ and large $p$,
\[
 (1-x/p)_+^{p+1}\ge(1-24L^2/p)e^{-x}-p^{-3}.
\]
If $x\le3L$ use $\log(1-u)\ge-u/(1-u)$ at $u=x/p$ and
$x(1+x)/(p-x)\le24L^2/p$. Otherwise $e^{-x}\le p^{-3}$.
Add the cells $j+I$ for $|j|\le J$, using the lower bound of
Lemma~\ref{lap} at zero. After division by $U_p$ we obtain
\[
 U_p^{-1}\int_\R |f|^p\ge 1+2D+2(1-24L^2/p)\sum_{j=1}^J e^{-x_j}-2J/p^3 .
\]
Now \eqref{exact} and $p(R_p-1)\to-1/4$ give \eqref{lower} with
$\eta_p=1-R_p(1-24L^2/p)$. Here $D\to0$ suffices since
$2pD(R_p-1)=o(1)$.

For the individual upper estimate put $C=A(j+1)$. On $|t|\le\rho$
the signed function $(-1)^jf(j+t)$ is positive for large $p$.
Applying the derivative bound to $f(x)-\cos(\pi x)$ between $j$
and $j+t$ gives
\[
 |f(j+t)|\le\cos(\pi t)+h_j-1+CD|t|
       \le(h_j+2CD\rho)\cos(\pi t),
\]
since $\cos(\pi t)\ge1/2$ and $h_j\le1$. Integration, including
the discarded part of the cell, gives the upper bound
$U_p\exp(-x_j+2CpD\rho)+o(B_p/p)$. Since $pD\rho=O(L\rho)=o(1)$,
this and the individual lower bound imply \eqref{cell}.
\end{proof}

\section{A finite cardinal comparison}\label{uppersec}

For $1\le j\le J$, the contribution of the $j$th sample to
\eqref{lower}, apart from the factor $1-\eta_p$ on the exponential,
is $b_jx+2pe^{-x}$. Its minimum occurs at $x=L+c_j$.
To approximate these values, we decrease the amplitude of the cosine by $L/p$ and restore
the value at the origin by adding $(L/p)\sinc(\pi z)$. Translates of
this last function permit separate adjustments at the other integers.
A small change of frequency leaves room for a sinc factor to control
the tail without exceeding type $\pi$.

Put
\[
 \delta=p^{-2},\quad N=\lceil p^2\rceil,\quad
 \beta=1-\delta/\pi,\quad d_p=L/3+S .
\]
The cutoff $N$ in the trial function is much larger than $J$ in
Lemma~\ref{peaks}. In particular, if $x\ge0$ and $\delta x\le\rho$,
the nearest integer to $x$ is at most $N$ for large $p$. Define
\begin{equation}\label{competitor}
 \begin{aligned}
 P_j(z)&=(-1)^j\bigl(\sinc(\pi(z-j))+\sinc(\pi(z+j))\bigr),\\
 \mathcal G_p(z)&=L\sinc(\pi z)-\sum_{j=1}^N c_jP_j(z),\\
 F_p(z)&=(1-L/p)\cos((\pi-\delta)z)\sinc(\delta z)+\mathcal G_p(z)/p .
 \end{aligned}
\end{equation}
The function $F_p$ is even, entire of type at most $\pi$, and
$F_p(0)=1$. For $1\le k\le N$ we have $(-1)^k\mathcal G_p(k)=-c_k$.
Consequently for each fixed $k\ge1$,
\[
 p(1-(-1)^k F_p(k))
 =L+c_k+(p-L)(1-\cos(\delta k)\sinc(\delta k))
 =L+c_k+o(1).
\]
For integrability use
$|\sinc u|\le\min(1,1/|u|)$ on the real line. It gives
$(1+|x|)|P_j(x)|\le 2(j+2)$ and the corresponding bound
$1+\delta^{-1}$ for the product in \eqref{competitor}.
Since $N\le 2p^2$ and $c_j=O(L)$ for $j\le N$, we may use
the coarse estimate $(1+|x|)|F_p(x)|=O(p^8)$. In particular,
$F_p\in\PW^p$ for $p>1$ and $\int_\R|F_p|^2=O(p^{16})$.

\subsection{The central window}
Fix $\eps>0$ and put $\sigma=(d_p+\eps)/p$. We claim that eventually
\begin{equation}\label{contest}
 |F_p(x)|\le\cos\bigl(\pi(1-\sigma)x\bigr)\qquad (|x|\le\rho).
\end{equation}
On $|x|\le\rho$ put $y=\pi x$. For $|y|\le1$,
\[
 -P_j(x)=\frac{b_j y\sin y}{1-x^2/j^2}
      \le b_j(1+y^2)y\sin y,\qquad
 \sinc y-\cos y\le\tfrac13(1+y^2)y\sin y .
\]
The first estimate follows by adding the two translates and using
$(1-x^2)^{-1}\le 1+(\pi x)^2$ on $I$. For the second, on $0\le y\le1$
use $\sin y-y\cos y=\int_0^y u\sin u\dd u\le y^3/3$ and
$y\le(1+y^2)\sin y$, the latter following from $\sin y\ge y-y^3/6$.
Then use evenness.
The change in the cosine from the frequency shift is at most
$\delta y\sin y$ by integration. Thus for large $p$,
\[
 0\le F_p(x)\le\cos y+
       \left(\delta+\frac{d_p}{p}(1+y^2)\right)y\sin y
       \le \cos((1-\sigma)y),\qquad |x|\le\rho.
\]
Here we used $\sum_{j\le N}b_jc_j\le S$. The coefficient of
$y\sin y$ is at most $\sigma-\sigma^2/2$, since
$p\delta+\pi^2d_p\rho^2+p\sigma^2/2=o(1)$. Now use the sine
concavity estimate in the proof of Lemma~\ref{lap} with $r=1-\sigma$. The central contribution is at most
$U_p/(1-\sigma)$.

\subsection{The nonzero windows}
We need uniform control as $N$ grows. Write $D_{kj}=(1+|k-j|)^{-1}$. For integers $k\ge1$,
$\sum_{j=1}^N D_{kj}\le4\log(N+1)$ by the harmonic sum bound.
If $x\ge0$ and $|x-k|\le1$, then $|P_j(x)|\le6D_{kj}$.
Indeed $1+|k-j|\le 2+|x\pm j|$, and
$(2+|u|)|\sinc(\pi u)|\le 3$. Take $k=\lfloor x\rfloor+1$. Since $c_j\le7L$ for $j\le N$ and
$\log(N+1)\le3L$ eventually, we get
$\|\mathcal G_p\|_\infty\le L+7L\cdot6\cdot12L\le505L^2$ by evenness. More precisely, for $|t|\le1/2$,
\[
 (-1)^kP_j(k+t)\ge
 \mathbf 1_{\{j=k\}}-(5+\pi^2)|t|D_{kj}.
\]
For nonzero integer $m$, use
$|\sinc(\pi(m+t))|\le |t|/(|m|-1/2)$, and for the diagonal term
use $\sinc(\pi t)\ge1-\pi^2t^2/6$. Summing, including the term
$L\sinc(\pi(k+t))$, gives
$(-1)^k\mathcal G_p(k+t)\le-c_k+O(\rho L^2)$ for $k\le N$, $|t|\le\rho$.

In the window $|x-k|\le\rho$, $\delta x\le\rho$, $1\le k\le N$,
both $a=\cos(\pi(\beta x-k))$ and $\sinc(\delta x)$ exceed $3/4$
eventually. The uniform bound on $\mathcal G_p$ fixes the sign. Thus
\[
 0\le(-1)^k F_p(x)
 \le (1-L/p)a+(-c_k+\eps/2)/p
 \le a\exp\bigl(-(L+c_k-\eps)/p\bigr).
\]
For the last inequality use $c_k\ge0$, $a\in[3/4,1]$ and
$1-u\le e^{-u}$. Since $|\beta x-k|\le1/2$ and $e^{-c_k}=b_k/2$,
integration on this window gives at most $e^\eps b_k U_p/(2p\beta)$
for the mass.

\subsection{The complement and the upper bound}
Outside these windows, their reflections and the central interval,
$|F_p|\le1-\rho^2/(4\pi^2)$. To see this, take $x\ge0$.
If $\delta x\ge\rho$, then $|\sinc(\delta x)|\le1-\rho^2/(2\pi^2)$.
Indeed, for $\rho\le u\le2$ use
$|\sinc u|=|\sinc(u/2)|\cos(u/2)\le1-u^2/(2\pi^2)$, and for
$u\ge2$ use $|\sinc u|\le1/u$. If $\delta x<\rho$, the nearest
integer $k$ satisfies $0\le k\le N$ and $|x-k|>\rho$, so
$\rho\le|\pi(x-k)-\delta x|\le\pi-\rho$.
Thus $|\cos((\pi-\delta)x)|\le1-\rho^2/(2\pi^2)$ in this case.
In both cases $505L^2/p=o(\rho^2)$. Retaining two powers for integration, the
remaining mass is $O(p^{16}\exp(-\sqrt p/(8\pi^2)))=o(U_p/p)$.
Adding both signs of each nonzero window and using $\sum b_k=1/3$
gives
\begin{equation}\label{envelope}
 M_p\le\frac{U_p}{1-\sigma}+\frac{e^\eps U_p}{3p\beta}+o(U_p/p).
\end{equation}

Since $p\sigma^2\to0$, $\beta\to1$ and $p(R_p-1)\to-1/4$, we get
\[
 \limsup_{p\to\infty}\left[p(M_p/B_p-1)-L/3\right]
 \le -\tfrac14+S+\eps+\tfrac13 e^\eps .
\]
Letting $\eps\downarrow0$ yields the upper bound $K=S+1/12$.

\section{Matching, spectral stability and the fixed zeros}\label{large-match}

\subsection{The excess above the minimum}
Return to $\ph$ and its probability law $\mu_p$. The key estimate
for the second terms is
\begin{equation}\label{weight}
 \sum_{j\ge1}b_j|x_j-L-c_j|=o(1).
\end{equation}
Here $x_j=pA_j$ as in Section~\ref{lowersec}. We retain the whole cost $2pD$ in \eqref{exact}, even though
\eqref{lower} uses the outer cells only through $J$. Put
\[
 u_j=x_j-L-c_j,\quad \Phi(u)=u+e^{-u}-1,\quad
 Q_p=2p\sum_{j=1}^J e^{-x_j},\quad
 T_p=\sum_{j>J}b_j(L+c_j+1).
\]
The omitted minimum $T_p$ is $O((L+1+\log J)/J)=o(1)$.
Since $2pe^{-x_j}=b_j e^{-u_j}$, the exact excess is
\begin{equation}\label{excess}
 E_p:=2pD+Q_p-(d_p+1/3)+T_p
   =\sum_{j\le J} b_j\Phi(u_j)+\sum_{j>J}b_jx_j\ge0 .
\end{equation}

We first bound the error $\eta_p Q_p$ in terms of this excess.
For $0<r<1$,
\[
 r|u|\le\Phi(u)+r^2.
\]
Indeed use the tangent $e^{-u}\ge a(1-u-\log a)$ with $a=1-r$
for $u\ge0$ and $a=1+r$ for $u<0$, then $\log a\le a-1$.
With $r=1/2$ this gives $e^{-u}\le 3\Phi(u)+3/2$. Hence
$Q_p\le 3E_p+1/2$. By Lemma~\ref{peaks}, since $D_p\to0$,
\[
 p(M_p/B_p-1)+\tfrac14
 \ge d_p+\tfrac13-T_p+(1-3\eta_p)E_p-\eta_p/2+o(1).
\]
Here $\eta_p\ge0$, and even $\eta_p\to0$ suffices. This proves
the sharp lower bound independently of the cardinal construction.
The upper bound of Section~\ref{uppersec} forces $E_p\to0$ and
proves the first expansion in \eqref{mass}, since $1/3-1/4=1/12$.
Taking reciprocals gives the second, as $L^2/p\to0$.

For any $0<r<1$, sum the tangent bound with weights $b_j$ for
$j\le J$. For $j>J$ use $|u_j|\le x_j+L+c_j$. Thus
$r\sum b_j|u_j|\le E_p+rT_p+r^2/3$. Take the upper limit and
then let $r\downarrow0$ to prove \eqref{weight}. In particular,
\eqref{exact} gives
\begin{equation}\label{D}
 2pD=L/3+S+o(1).
\end{equation}
To recover the curvature, compare the coefficient of $x^2$ at zero
in \eqref{prod} and \eqref{rep}. Indeed
$(1-\cos(2\pi xt))/x^2\le 2\pi^2t^2$, so dominated convergence
and the product coefficient in \eqref{cubic} give
\[
 \sum_{n\ge1}\tau_n(p)^{-2}=2\pi^2v,\qquad
 \kappa_p=\frac{\pi^2p}{6}\left(\tfrac14-D\right).
\]
Substitution of \eqref{D} proves \eqref{curve}.

\begin{corollary}[Distribution of the outer mass]\label{cellmass}
The positive and negative cells at distance $j$ together satisfy
\[
 \sum_{j\ge1}\left|\frac{2p}{B_p}\int_{j+I}|\ph|^p-b_j\right|\to0 .
\]
Thus, conditional on being outside $I$ under the probability law
$|\ph(x)|^p\dd x/M_p$, the absolute value of the nearest integer
converges in total variation to the distribution $6/(\pi^2j^2)$.
\end{corollary}
\begin{proof}
Let $m_{p,j}=(2p/B_p)\int_{j+I}|\ph|^p$. For each fixed $j$,
\eqref{weight} gives $x_j-L\to c_j$. Hence the lower estimate
for the individual cell in Lemma~\ref{peaks} gives
$\liminf m_{p,j}\ge2e^{-c_j}=b_j$. By evenness and the central
lower bound, every finite partial sum satisfies
\[
 \sum_{j=1}^n m_{p,j}
 \le p\{M_p/B_p-(1+2D)R_p\}\longrightarrow K-S+\tfrac14=\tfrac13.
\]
The same upper bound holds for the full sum. Since $\sum b_j=1/3$,
the finite lower bounds force convergence of the sum to $1/3$.
For fixed $j$ and $n\ge j$ they also give
$\limsup_p m_{p,j}\le1/3-\sum_{k\le n,\,k\ne j}b_k$.
Let $n\to\infty$ to obtain convergence of each coordinate.
Truncation gives convergence in $\ell^1$. By evenness and
$M_p/B_p\to1$, we also have
$(p/M_p)\int_{\R\setminus I}|\ph|^p\to1/3$. Dividing by the sums
gives the conditional law.
\end{proof}

\begin{proposition}[The spectral law]\label{spectral}
For $H$ as in \eqref{functional},
\begin{equation}\label{testing}
 p\E H(d)=L\int_0^1 H(s)\dd s+\T(H)+o(1)
\end{equation}
uniformly on families with a common bound on $\sup_j j^2|a_j(H)|$.
In particular, with $\nu=(\delta_{-1/2}+\delta_{1/2})/2$ and the usual
distance on $\R$,
\begin{equation}\label{transport}
 pW_1(\mu_p,\nu)=p\E d=L/4+\sum_{j\ {\rm odd}} b_j c_j+o(1).
\end{equation}
Also $(p/L)\mu_p$ converges vaguely to Lebesgue measure on $(-1/2,1/2)$.
\end{proposition}
\begin{proof}
The Fourier series of an even continuous test with the stated decay
is absolutely convergent. Pairing the positive and negative frequencies
and using $H(0)=0$ gives \eqref{functional}. Termwise integration
then bounds the error in \eqref{testing} by
$\sup_j|a_j(H)/b_j|$ times the left side of \eqref{weight}.

To test the distance $d$ put $B(s)=2s(1-s)$ on $[0,1]$.
For $0\le s\le1/2$,
$2s=B(s)-B(1/2-s)+B(1/2)$. Inserting the series from
Section~\ref{lowersec} gives the tent function $\min(s,1-s)$
by reflection, with mean $1/4$ and coefficients $b_j$ for odd $j$
and zero otherwise. Every coupling with $\nu$ costs at least $\E d$.
An optimal coupling is the equal mixture of the laws of
$(|Y|,1/2)$ and $(-|Y|,-1/2)$, which has the required marginals by
symmetry and splits any atom at zero equally. This proves \eqref{transport}.

For the vague limit take $h$ continuous with compact support in
$(-1/2,1/2)$, extended by zero. Set
\[
 H(s)=\tfrac12\{h(1/2-s)+h(s-1/2)\},\qquad u=\cos(2\pi s).
\]
Then $\E H(d)=\int h\dd\mu_p$ and $\int_0^1 H=\int_I h$.
By $H(1-s)=H(s)$ and vanishing near both endpoints,
$H(s)=(1-u)Q(u)$ with $Q$ continuous on $[-1,1]$. Indeed on
$u<1$ use $Q(u)=H(\arccos(u)/(2\pi))/(1-u)$ and set $Q(1)=0$.
Approximate $Q$ uniformly by polynomials $P$. Each $(1-u)P(u)$
is a finite cosine sum vanishing at zero, so \eqref{testing}
applies. An approximation error $\eps$ is multiplied by $1-u$,
which has integral one on $[0,1]$. Also
$(p/L)\E(1-\cos(2\pi d))\to1$ by the same formula. Thus the
limiting error is at most $2\eps$, proving the assertion.
\end{proof}

\subsection{The analytic expansion}
For $z\in\C$ put $w=\pi z$ and
$H_z^*(s)=\cos(w(1-2s))-\cos w$ on $[0,1]$. The periodic
extension is continuous and even. Write
$\gamma_j(w)=\int_0^1\cos(w(1-2s))e^{-2\pi ijs}\dd s$.
Two integrations by parts, retaining the difference of the endpoint
derivatives, give
\[
 \pi^2j^2\gamma_j(w)=w^2\gamma_j(w)-w\sin w\qquad (j\ne0).
\]
Thus $a_j(H_z^*)=-2\gamma_j(w)=O(j^{-2})$ uniformly on compact
$z$-sets, and $\gamma_0(w)=\sinc w$. Apply \eqref{testing}
separately to the real and imaginary parts. Since
$\E H_z^*(d)=\ph(z)-\cos(\pi z)$, we obtain
\begin{equation}\label{profile}
 \ph(z)=\cos(\pi z)+\frac Lp\bigl(\sinc(\pi z)-\cos(\pi z)\bigr)
             +\frac{\T(H_z^*)}{p}+o(p^{-1})
\end{equation}
locally uniformly. After subtracting the first two terms and
multiplying by $p$, the resulting entire functions converge locally
uniformly to $\T(H_z^*)$. Hence this limit is entire and
\eqref{profile} holds after any fixed number of differentiations
by Cauchy's formula.

\subsection{The indexed zeros}
Write $z_n=n-1/2$, $m=2n-1$. At $z_n$ we have
$H_{z_n}^*(s)=(-1)^{n-1}H_n(s)$ with $H_n(s)=\sin(m\pi s)$.
Integrating twice by parts and using $H_n'(1)-H_n'(0)=-2m\pi$
gives
\[
 \int_0^1 H_n(s)\dd s=\frac{2}{m\pi},\qquad
 a_j(H_n)=\frac{4m}{\pi(4j^2-m^2)} .
\]
The denominator never vanishes, and $a_j(H_n)=O_n(j^{-2})$.
Thus \eqref{testing} with $H=H_n$ gives
\[
 (-1)^{n-1}p\ph(z_n)=\frac{2L}{m\pi}+\T(H_n)+o(1).
\]

To identify the index, apply the value and derivative estimates of
Section~\ref{large-leading} with $R=n+1$ and put $e=A(R) D$.
For $e<1/2$, in each $[k-1,k]$, $1\le k\le n$, the signed function
$(-1)^{k-1}\ph$ is positive on the left quarter and negative on
the right quarter. On the middle half its derivative is at most
$-\pi/4$ since $\cos(\pi(x-z_k))\ge1/2$ there.
Thus there is exactly one simple zero in each interval, and they are
the first $n$ positive zeros. The mean value theorem gives
$|\tau_n-z_n|\le 4e/\pi=O_n(L/p)$ by \eqref{D}. At every intermediate
point $\xi$ we have
\[
 |(-1)^{n-1}\ph'(\xi)+\pi|
 \le e+\pi^2|\xi-z_n|=O_n(L/p).
\]
Use the mean value theorem between $z_n$ and $\tau_n$ in the
displayed formula for $\ph(z_n)$. The derivative error contributes
$O_n(L^2/p^2)=o_n(p^{-1})$ to the displacement, proving \eqref{fixed}
and completing Theorem~\ref{large}.

\subsection*{A growing range of zeros}
The localization is uniform whenever the positive integers $N=N(p)$
satisfy $N\log p/p\to0$. Indeed \eqref{D} gives $A(N+1)D\to0$.
The same value and derivative estimates with $R=N+1$ therefore give
\begin{equation}\label{grow}
 \max_{1\le n\le N}|\tau_n(p)-(n-1/2)|
 \le \frac{4}{\pi}A(N+1)D\longrightarrow0 .
\end{equation}
In particular $\tau_{n+1}(p)-\tau_n(p)\to1$ uniformly for $1\le n<N$.
The constant term in \eqref{fixed} is asserted for fixed $n$.
\section{The zero scale as the exponent tends to zero}\label{smallsec}
We first give bounds independent of the limiting conformal map.
They also give a check on the normalization of the limit.

\begin{proposition}\label{elementary}
For $0<p<1$ every real zero $a$ of a normalized minimizer satisfies
\begin{equation}\label{delete}
 |a|\ge\tfrac12 M_p(1-p)^{1/p}.
\end{equation}
For every $p>0$ we also have
\begin{equation}\label{improved}
 p\tau_1\le\max\{1,e(pM_p)^2\},\qquad
 (\log 5)\,\tau_1\sum_{n\ge1}\tau_n^{-2}\le 2\pi .
\end{equation}
\end{proposition}
\begin{proof}
Translation and normalization show that $U=|\ph|^p\le1$.
The quotient $\ph(z)/(1-z/a)$ has a removable singularity and is
admissible, since division preserves the type and improves decay at
infinity. Put $R=M_p/2$. Minimality and the bound on $U$ give
\[
 M_p\le |a|^p\int_\R U(x)|x-a|^{-p}\dd x
 \le |a|^p\int_{-R}^R |u|^{-p}\dd u
 = M_p (|a|/R)^p/(1-p).
\]
For the second inequality integrate
$(U-\mathbf1_{[a-R,a+R]})(|x-a|^{-p}-R^{-p})\le0$.
This proves \eqref{delete}.

Put $t=\tau_1$. The exponential type bound gives
$|\ph(2it)|\le e^{2\pi t}$. At this point the factors in
\eqref{prod} are positive and exceed one. Concavity on $[0,1]$ gives
$\log(1+4u)\ge u\log 5$. Hence
\[
  t^2(\log 5)\sum_{n\ge1}\tau_n^{-2}
  \le\sum_{n\ge1}\log(1+4t^2/\tau_n^2)\le 2\pi t .
\]
On $0\le u\le1/4$ we have $\log(1-u)\ge-4u\log(4/3)$.
Using $16\log(4/3)\le 3\log 5$ and $\pi<4$, we obtain
$|\ph(x)|\ge e^{-6x^2/t}$ for $|x|\le t/2$.
If $pt\ge1$, set $R=\sqrt{t/p}\le t$. The tangent to $e^{-z}$ at
$z=1/2$ gives
\[
 M_p\ge e^{-1/2}\int_{-R/2}^{R/2}
           (3/2-6x^2/R^2)\dd x=e^{-1/2}R .
\]
Squaring proves the first bound in \eqref{improved}. If $pt<1$ it
holds immediately.
\end{proof}
\subsection*{The finite-exponent maps}
We prove Theorem~\ref{small} and both limits in \cite[Conjecture~9.10]{BCOS}.
An arbitrary dilation of the half-plane would change the value
predicted for the first zero. We fix the dilation in a coordinate
shared by the domains, compare three boundary points at a time, and
then pass to the zero grid.

Write $\HH=\{z:\Im z>0\}$ and $0<p\le1/2$. The fixed-exponent input
from \cite[Sections 3--4]{ORS} has the following form. Put
\[
 G_p(z)=z\int_\R\frac{x|\ph(x)|^p}{x-z}\dd x,\quad
 W_p'(z)=\frac{M_p}{G_p(z)},\quad
 W_p(z)-\log z\longrightarrow0\quad(z\to0,\ z\in\HH).
\]
Then $\Psi_p=W_p-\log(M_p/\pi)$ maps $\HH$ conformally onto
$\Delta_p$. In coordinates $w=u+iv$, this domain contains $0\le v\le\pi$.
Below that strip it is given by $u>b_p(v)$, where
\begin{equation}\label{pockets}
 b_p(v)=
 \begin{cases}
  \log\sin(-v),&-\pi/2<v<0,\\
  \log\cos\!\big(\dist(-v-\pi/2,\pi p\N_0)\big),& v\le-\pi/2.
 \end{cases}
\end{equation}
Here $\N_0=\{0,1,\ldots\}$. The upper part is the reflection
about $v=\pi/2$. Indeed, the largest of the shifted log-sine
graphs defining the deleted regions of \cite{ORS} comes from the
nearest admissible shift. The forward map has a limit at each
nonzero real point. Successive open zero intervals map onto the
open boundary arcs, with reflected arcs on the other side.
In particular, for $n\ge1$,
\begin{equation}\label{corner}
 \Psi_p(\tau_n)=\log\cos(\pi p/2)-i\pi\big(\tfrac12+p(n-\tfrac12)\big).
\end{equation}
These are boundary values from $\HH$. This fixed-exponent theorem
supplies no estimate uniform in $p$.

Define $\Delta_0$ by replacing the second branch in \eqref{pockets}
by zero. Write $S_p(w)=w+r_p(v)$, where $r_p=b_p-b_0$ below
the strip, $r_p=0$ in the strip and $r_p(v)=r_p(\pi-v)$ above it.
Put $S_0=\id$. The shear $S_p$ takes $\Delta_0$ homeomorphically
onto $\Delta_p$. The distance to the grid is $1$-Lipschitz and
at most $\pi p/2$ on the lower ray. Since $\tan(\pi p/2)\le\pi p$,
the Lipschitz constant of $r_p$ is at most $\pi p$, also across the joins.

\subsection*{The inverse at a finite boundary point}
Put $V_p=(\pi/M_p)\Psi_p^{-1}$. Let $w$ be a finite boundary point
and $x\ne0$ a real point with forward limit $w$, supplied by the arc
and corner correspondence. The unscaled inverse has $x$ as a cluster
value at $w$. Its finite cluster values are real, since an interior
cluster value would map to $w$. Their set $C\subset\R$ is closed and
has empty interior. Otherwise on some open interval avoiding zero
the forward trace would be constantly $w$. Subtract $w$ and reflect
across the interval. The identity theorem contradicts injectivity.

If the inverse did not tend to $x$, there would be an $\eps>0$ and
points arbitrarily close to $w$ whose images under the inverse have
distance at least $\eps$ from $x$. Choose $0<r<\eps$ with both
$x-r$ and $x+r$ outside $C$, using the two dense open sets of allowed
radii. Subtracting the boundary graph in local coordinates gives
connected interior neighborhoods shrinking to $w$. The inverse on
each neighborhood takes values on both sides of the circle $|z-x|=r$.
Compactness then gives a cluster value on that circle, a contradiction.
This excludes escape to infinity as well. The resulting boundary values extend the inverse
continuously by density. Its boundary values are nonzero since
$\Re\Psi_p(z)\to-\infty$ as $z\to0$. Two boundary points with the
same inverse value coincide by uniqueness of the forward limit.

\subsection*{A common coordinate at the left end}
For $\Re w<-1$ the domains agree, since
$\log\cos(\pi p/2)>-1$. Their boundary in the coordinate
$\zeta=e^w$ lies on $\Im\zeta=-|\zeta|^2$. Use
\begin{equation}\label{end-chart}
 q=\chi(w)=\frac{\zeta}{1-i\zeta},\qquad
 \Im q=\frac{\Im\zeta+|\zeta|^2}{|1-i\zeta|^2},\qquad
 \ell(q)=\log\!\left(\frac{q}{i(1+iq)}\right)+i\pi/2 .
\end{equation}
The logarithm is principal. For $\Im q>0$, $|q|<\rho=e^{-1}/2$,
one has $|q/(1+iq)|<e^{-1}$. The formula for $\Im q$
and the choice $-\pi/2<\Im\ell<3\pi/2$ place $\ell(q)$ in the common
end. The nonzero real diameter lifts to its two boundary arcs. The
exponential is injective in this open strip of width $2\pi$.

We have $V_p(\ell(q))\to0$ as $q\to0$ in the upper half-disk.
Indeed, writing $c=\pi/M_p$, we have
$e^{\Psi_p(z)}\sim cz$ as $z\to0$ in $\HH$. For arbitrarily small
$a>0$, on $|cz|=a$ the modulus of this exponential exceeds $a/2$.
On the other hand, $|e^{\ell(q)}|\le2|q|$. Thus for $|q|<a/4$ the
connected image under $V_p\circ\ell$ avoids the circle of radius $a$.
It meets its interior by taking $q=\chi(\Psi_p(z))$ with $z$ close
to zero, so it lies inside. Schwarz reflection gives a holomorphic
branch $B_p$ on $|q|<\rho$ with $B_p(0)=0$. Along the same approach,
$B_p(q)=cz$ and $q\sim cz$, so $B_p'(0)=1$.

\subsection*{Constructing the limiting map}\label{sec:opening}
We separate the horizontal end from the end along the unbounded
rays of the boundary. Put
\[
 \xi=w+1-i\pi/2,\qquad
 Q(w)=\xi+\sqrt{\xi^2+100},
\]
using the principal square root. On $\overline{\Delta_0}$, if
$\Re\xi=0$ then $\Re w=-1$ and $|\Im\xi|\le\pi$. Thus the
radicand avoids the nonpositive real axis. The map is analytic near
every finite point of the closure. Its value is nonzero, and
$2\xi=Q-100/Q$ gives a continuous inverse away from zero.

As $\Re w\to-\infty$, the nonnegative real part of the root gives
$|100/Q|\ge-\Re\xi$, so $Q\to0$. If $\Re w\ge0$ then
$\Re Q\ge1$ and the inverse formula gives $|Q|\to\infty$ as
$|w|\to\infty$. Consequently the frontier of $Q(\Delta_0)$ consists
of $0$ and the images of the two finite graphs. Indeed the inverse
formula recovers the limit of any sequence with a nonzero finite
image limit, and the real axis in $\Delta_0$ approaches the horizontal
end.

Parametrize the lower graph by $w=b_0(-t)-it$ for $t>0$ and
the upper graph by $w=b_0(t)+i(\pi-t)$ for $t<0$. Apply $Q$ and set
the value at zero to zero. The resulting curve $\gamma\colon\R\to\C$ is
continuous, injective and proper. Adding the point at infinity gives a Jordan
curve on the sphere.
Apply the unbounded Jordan-domain version of the Carath\'eodory
theorem \cite{Tau} to the open connected set $\Omega=Q(\Delta_0)$.
It gives a conformal bijection $G\colon\HH\to\Omega$ extending
homeomorphically to the finite closures. Take $a=G^{-1}(0)\in\R$.
Then
\[
 U(w)=G^{-1}(Q(w))-a,\qquad U^{-1}(z)=Q^{-1}(G(z+a)).
\]
In particular $U$ is a conformal bijection $\Delta_0\to\HH$ continuous
on the finite closure, $U(\ell(q))\to0$, and $U^{-1}$ has a finite
limit at every real $x\ne0$. These are precisely the properties
required of an unnormalized chart in the rest of the proof.

\subsection*{Fixing the scale}
Let $U$ be any chart with these properties. Its finite boundary values
are real by continuity of the interior inverse. Reflect $U\circ\ell$
across the real diameter, obtaining $F$ with $F(0)=0$. For
$0<R<\rho$ define
\[
 P_F(z)=(R^2-z^2)F(z)/z,\qquad P_F(0)=R^2F'(0).
\]
On $|z|=R$, $\Re P_F(z)=2\Im z\,\Im F(z)\ge0$ with strict
inequality at $iR$. The maximum principle applied to $\exp(-P_F)$
gives $\Re P_F(0)>0$. Reflection makes $F'(0)$ real. Set
$V_0=U/F'(0)$ and denote its reflected branch by $B_0$.

No finite boundary point of $\Delta_0$ maps to zero. In fact the
local inverse of $B_0$ at zero takes a small upper half-disk
into the upper half-plane by reflection and the sign of the imaginary
part. If $V_0(w_j)\to0$ for interior points, composing this local
inverse with $\ell$ recovers $w_j$ by injectivity. Then
$e^{w_j}\to0$, which is impossible for $w_j$ converging to a finite
point. At any nonzero real value the inverse limit is unique, so the
finite boundary trace of $V_0$ is injective.

For every normalized branch $B=B_s$, $0\le s\le1/2$, the
same maximum principle gives $\Re P_B\ge0$ and $P_B(0)=R^2$. The
Borel--Carath\'eodory inequality applied to $R^2-P_B$ gives
$|R^2-P_B(z)|\le 2R^2|z|/(R-|z|)$. Solving for $B$ on the real
diameter gives
\begin{equation}\label{tangent}
 |B_s(x)-x|\le 8x^2/R,\qquad |x|\le R/2.
\end{equation}

\subsection*{A three-point boundary estimate}
Let $0<p\le1/2$, $0\le s\le1/2$. Write $h=h_{p,s}$ for the
real boundary values of the half-plane homeomorphism
\[
 V_p\circ S_p\circ S_s^{-1}\circ V_s^{-1}.
\]
At $x\ne0$ the inverse limit under $V_s$ is a finite graph point.
The transition is continuous there and is injective on the nonzero
real axis by the two boundary correspondences. At zero the local inverse branch of $B_s$ gives
a continuous extension with $h(0)=0$. In fact the identity
\[
 h(B_s(y))=V_p(\ell(y))=B_p(y),\qquad |y|<\rho,
\]
holds on the entire common diameter. For $y\ne0$ the point $\ell(y)$
lies on the common boundary, both shears fix it, and the inverse
boundary correspondence recovers it from $B_s(y)$. At $y=0$ use
continuity. Thus the trace is continuous and injective on $\R$, and
the unit derivatives at zero fix its increasing orientation.

For an increasing function $f$ and $d>0$ write
\[
 R_f(a,d)=\frac{f(a+d)-f(a)}{f(a+2d)-f(a)},\qquad
 J(r)=\int_0^1\frac{\dd y}{\sqrt{y(1-y)(1-ry)}} .
\]
We claim that $r=R_h(a,d)$ and $K=(1+\pi(p+s))^2$ satisfy
\begin{equation}\label{ratio}
 K^{-1}\le\frac{J(r)}{J(1-r)}\le K,\qquad
 |r-\tfrac12|\le 2J(\tfrac12)(K-1).
\end{equation}

To construct the required rectangle take the primitive, zero at
the boundary point $0$, with derivative
\[
 \exp\left(\tfrac12\left(i\pi/2-
   \sum_{b\in\{0,r,1\}}\log(-i(z-b))\right)\right).
\]
The three logarithms use the branch on the right half-plane.
From left to right the four intervals cut out by $0,r,1$
have directions $-i,1,i,-1$. Integrating over the two bounded
intervals with $x=ry$ and $x=1-(1-r)y$ gives the lengths $J(r)$
and $J(1-r)$. The inverse square-root singularities are integrable.
At infinity the derivative is $O(|z|^{-3/2})$, so integration on
a large semicircle identifies the two remaining endpoints. The
trace goes once around the rectangle. The maximum principle for
the two coordinates, followed by openness, puts the image in its
interior. The boundary behavior, including at infinity, makes the
map proper there. Hence the image is both open and relatively closed.
The derivative never vanishes, so this is a covering of a convex
rectangle by a connected domain and therefore a bijection. The
unique trace preimages give continuous inverse limits on the open
sides by compactness of the closed half-plane on the sphere.

For $r=1/2$ divide the rectangle map by $W=J(1/2)$ to get a unit
square. Map this square back to $\HH$, apply $z\mapsto a+2dz$
and the half-plane transition, then rescale its image triple
affinely to $0,r,1$ and apply the rectangle map. The resulting $H$
is injective into the rectangle of width $A=J(r)$ and height
$B=J(1-r)$ and respects the four open sides. It is locally Lipschitz.
Between conformal factors its differential is a shear with
off-diagonal entry bounded by $\pi(p+s)$ almost everywhere.
Indeed the exceptional heights of the Lipschitz shift are null,
and conformal changes of coordinate with smooth local inverses
preserve null sets. Thus
\[
 |\partial_jH|^2\le K|\det DH|\quad(j=1,2)
 \qquad\text{a.e.},\qquad
 \int_{(0,1)^2}|\det DH|\le AB .
\]
The integral estimate is the injective change-of-variables formula.
The horizontal sections of the first coordinate run from $0$ to $A$.
Apply Cauchy--Schwarz on compact subintervals, pass to the endpoints
and integrate in the transverse direction. This gives $A^2\le KAB$.
The vertical argument gives $B^2\le KAB$. Finally, for $0<v\le u<1$
the difference of the integrands defining $J(u)-J(v)$ is at least
$(u-v)y/2$, by rationalizing the difference of square roots. Hence
$J(u)-J(v)\ge(u-v)/4$. The smaller side is at most $W$, proving
\eqref{ratio}.

\subsection*{Compact convergence}
Let $\eta=2J(1/2)(2\pi+\pi^2)(p+s)$.
For $\eta\le1/6$, the midpoint bound and $h(0)=0$ give
\[
 |h(x)-x|\le 3|h(x/2)-x/2|+3\eta |x|.
\]
For $|x|\le R/32$, the point $x$ lies between $B_s(x-32x^2/R)$ and
$B_s(x+32x^2/R)$ by \eqref{tangent}. Both arguments $x\pm32x^2/R$ have modulus at most $2|x|$, and
$h\circ B_s=B_p$ there. Thus
$|h(x)-x|\le64x^2/R$ for $|x|\le R/32$. Iterating, for
$2^{-k}|x|\le R/32$ we have
\begin{equation}\label{dyadic}
 |h(x)-x|\le(3/4)^k\,64x^2/R+6\cdot3^k\eta |x|.
\end{equation}
First choose $k$ large on a fixed compact interval and then take $p,s$
small. Thus $h_{p,s}\to\id$ locally uniformly on $\R$. The same bound
with $\eta\le1/6$ gives uniform bounds on each bounded interval with
a parameter cutoff independent of the interval.

\subsection*{The trace and the zero grid}
For $t\ge0$ let $w_t=-i\pi(1/2+t)$ and set
\begin{equation}\label{limitmap}
 g_p(t)=V_p(S_p(w_t)),\qquad \theta(t)=V_0(w_t),\qquad
 T(t)=\frac{m_0}{\pi}\theta(t).
\end{equation}
The boundary values in this formula are real.
Since $g_p=h_{p,0}\circ\theta$, \eqref{dyadic} proves $g_p\to\theta$
uniformly on compact intervals. We record also the comparison that
uses only positive exponents. For $p,s>0$,
$g_p=h_{p,s}\circ g_s$. Fixing one sufficiently small $s$ in
\eqref{dyadic} bounds the $g_p$ uniformly on each compact interval.
Letting both parameters tend to zero then proves the uniform Cauchy
criterion there. Uniqueness of limits identifies this second trace
with $\theta$. In particular the value of $\theta$ is the same for
every chart constructed and normalized as above.

Here is a direct check of the scalar limit in \eqref{limitmap}.
For $p,q>0$, take $k=\lceil p/q\rceil$. Since $|\ph|\le1$ on
$\R$, the competitor $\ph(z/k)^k$ has type at most $\pi$ and
$M_q\le kM_p$. Hence $qM_q\le(p+q)M_p$. Take the upper limit as
$q\downarrow0$ for fixed $p$, then the infimum in $p$. The reverse
lower bound is immediate. Thus $m_0=\inf_{p>0}pM_p$ exists and is finite.
Positivity will follow from the zero count.

The point $S_p(w_{p(n-1/2)})$ is exactly the corner in \eqref{corner}.
Inverting and keeping the half-step gives
\begin{equation}\label{grid-sample}
 p\tau_n(p)=\frac{pM_p}{\pi}\,g_p\big(p(n-1/2)\big),\qquad n\ge1.
\end{equation}
The uniform trace convergence and uniform continuity of $\theta$
on compact intervals give \eqref{grid}. The zero count proved in Section~\ref{compact} by
dividing out the first $n$ positive zeros gives
\[
 n\le E_0\tau_n,\qquad E_0=3\pi/\log 2 .
\]
Taking $n=\lfloor t/p\rfloor+1$ gives $t\le E_0T(t)$.
At $t=1$ this excludes $m_0=0$. The same sampling rule and the
order of the zeros give monotonicity of $T$. It is strictly increasing
by injectivity of the finite boundary trace of $V_0$. At $n=1$,
\eqref{delete} gives $T(0)\ge m_0/(2e)>0$. Thus every fixed index
has the same strictly positive scaled limit.

For the curvature put $H_p(t)=(p\tau_{\lfloor t/p\rfloor+1})^{-2}$
on $[0,\infty)$. This step function tends pointwise to $T^{-2}$.
It is eventually bounded by $4/T(0)^2$ on $[0,1]$ and by
$E_0^2/t^2$ for $t>1$. Dominated convergence and
$\int_0^\infty H_p=12\kappa_p/p^2$ give the stated integral.
Since $C_p/p=(pM_p)^{-1}$, this proves Theorem~\ref{small}.

Taking limits in \eqref{delete} and \eqref{improved} using
Theorem~\ref{small} gives the two estimates
\begin{equation}\label{limiting-bounds}
 \frac{m_0}{2e}\le T(0)\le\max\{1,e m_0^2\},\qquad
 T(0)\int_0^\infty \frac{\dd t}{T(t)^2}\le\frac{2\pi}{\log 5}.
\end{equation}
For the second, multiply the scaled first zero by
$12\kappa_p/p^2$. The factors of $p$ cancel before passage to the limit.

\subsection*{Both endpoints of Conjecture 9.10}
For clarity we include the shorter large-$p$ argument used in the
formal endpoint theorem. The leading comparison in
Section~\ref{large-leading} gives
$D_p=1/4-\int t^2\dd\mu_p(t)\to0$. It is strictly positive, since
a law supported on the two endpoints would give $\cos\pi x$, whose
absolute $p$th power is not integrable.
The cosine representation yields
\[
 |\ph(x)-\cos\pi x|\le 4\pi |x|D_p
\]
by $1/2-|t|\le2(1/4-t^2)$. The cosine integrands are positive for
$0\le x<1/2$, and $\ph(1)<0$ eventually. By continuity there
is a least positive zero $\tau_1\in[1/2,1]$. In fact,
\begin{equation}\label{two}
  \frac{2D_p}{\pi}\le \tau_1-\tfrac12\le 2\pi D_p .
\end{equation}
For the lower bound, $\cos\pi t\ge2(1/2-|t|)\ge2(1/4-t^2)$
on the support, and $\ph$ is $\pi$-Lipschitz on $\R$.
For the upper bound use
$|\cos\pi\tau_1|=\sin\pi(\tau_1-1/2)\ge2(\tau_1-1/2)$.
It follows that $\tau_1(p)\to1/2$ from above. Together with
\eqref{grid-sample} this proves both assertions of \cite[Conjecture~9.10]{BCOS}.
In particular, if
\[
 Z_p=\{x>0:f(x)=0\text{ for some normalized minimizer } f\},
\]
then $\inf Z_p$ is attained and equals $\tau_1(p)$ by uniqueness
and the increasing enumeration. Its small-exponent limit after
multiplication by $p$ is $L_0=m_0\theta(0)/\pi$, independently of
the chart. Only existence of this constant and the bounds
\eqref{limiting-bounds} are needed here.

\subsection*{Difference quotients at the junction}
\begin{corollary}[Spacing in the small-exponent limit]\label{spacing}
The function $T$ is continuously differentiable on $[0,\infty)$. If $p\downarrow0$ and $n=n(p)\ge1$ with $pn\to t\ge0$, then
$\tau_{n+1}(p)-\tau_n(p)\to T'(t)>0$, using the right derivative
at zero.
\end{corollary}
\begin{proof}
First we control the limiting trace on short intervals.
We claim that, uniformly for $x$ in compact subsets of $[0,\infty)$ and small $h>0$,
\begin{equation}\label{eq:window-midpoint}
 \left|R_\theta(x,h)-\tfrac12\right|\le C h^{1/3}.
\end{equation}
The difficulty at $x=0$ is that the vertical ray ends there. We extend
the boundary parametrization a short distance along the curved arc.

Write $h=r^3$ and $D=4\pi r\le\pi/4$.
For $w=-i\pi(z+1/2)$, $v=\Im w$, set
\[
 d(v)=\max\{0,D-|v+\pi/2-D|\},\qquad
 B(z)=w+\log\cos d(v)+r_p(v).
\]
The turn $z\mapsto w$ sends $\HH$ to the right half-plane.
For $-\pi/2\le v<0$ we have $d(v)\le v+\pi/2$, with equality up to
$v=-\pi/2+D$. Thus $\log\cos d(v)\ge\log\sin(-v)$ there.
The term $\log\cos d(v)$ vanishes for $v\le-\pi/2$ and for $v\ge0$. Consequently
$B$ maps $\HH$ injectively into $\Delta_p$, and $B(t)$ lies on its
lower boundary for $t\ge-4r$. On this interval $V_p\circ B$ has a continuous
strictly increasing real trace. Indeed the boundary correspondence gives
injectivity and the first two zero images fix the orientation.
The trace equals $g_p$ for $t\ge0$. The horizontal displacement has
Lipschitz constant at most
$c=\tan D+\pi p\le 8\pi r+\pi p$.

Use the square and rectangle maps from the proof of \eqref{ratio}.
Map the square back to $\HH$ and apply
$u\mapsto x+2hu$. Next apply $V_p\circ B$, then the rectangle map normalized
at the three image points $g_p(x),g_p(x+h),g_p(x+2h)$ and $\infty$.
The resulting map $H$ is injective into a rectangle of width
$A=J(R)$ and height $B_*=J(1-R)$, where $R=R_{g_p}(x,h)$.

Only the top part of the left side can lose its boundary correspondence.
Indeed, the density of the square map on $s<0$ is at most
$|s|^{-3/2}/W$. Thus a real $u\le-2/r^2$ lies within arclength
\[
 \frac1W\int_{-\infty}^u |s|^{-3/2}\,ds
 =\frac{2}{W\sqrt{|u|}}\le \frac{8r}{W}
\]
of the top left corner in square coordinates. Below height $1-\eta$,
where $\eta=8r/W<1/2$, the left side therefore corresponds to
$x+2hu\ge-4r$. Every horizontal section below this height joins the
vertical sides of the rectangle, and every interior vertical section
joins its horizontal sides.

Between conformal factors the differential of $H$ is a shear with
determinant one and norm at most $1+c$. Thus
$|\partial_jH|^2\le K|\det DH|$ almost everywhere, $K=(1+c)^2$.
The area integral is at most $AB_*$. Applying Cauchy--Schwarz on the
indicated sections and integrating gives
\[
 (1-\eta)A^2\le KAB_*,\qquad B_*^2\le KAB_*.
\]
One may first truncate each section inside the square and pass to its
endpoints by continuity. No surjectivity onto the rectangle is needed.
Hence both $A/B_*$ and $B_*/A$ are at most $K/(1-\eta)=1+O(r)$ for $p\le r$.
Using $J(u)-J(v)\ge(u-v)/4$ for $u\ge v$ and the bound $W$ on the
shorter side, we get $|R-1/2|=O(r)$. Fix $r$ and let $p\downarrow0$.
The denominators of the limiting ratios are positive by strict
increase, giving \eqref{eq:window-midpoint}.

Put $Q_g(x,h)=(g(x+h)-g(x))/h$. The identity
$Q_g(x,h)/Q_g(x,2h)=2R_g(x,h)$ shows that consecutive terms of
$\log Q_\theta(x,2^{-k})$ differ by $O(2^{-k/3})$. They converge
locally uniformly, and exponentiating gives a continuous limit
$D_*(x)>0$ of the dyadic slopes. For $0\le a<b$ let $\lambda$ be the
secant slope on $[a,b]$. The function $\theta(x)-\lambda x$ takes
equal endpoint values, so its maximum and minimum can each be attained
in $[a,b)$. Forward dyadic increments there give $D_*\le\lambda$ at
the maximum and $D_*\ge\lambda$ at the minimum. Thus every secant
slope is an intermediate value of $D_*$ on its interval. Shrinking
the interval proves $\theta'=D_*$, including the right derivative at zero.

It remains to pass to intervals whose length depends on $p$.
Put $x=p(n-1/2)$, $X=\theta(x)$ and
$d=\theta(x+p)-\theta(x)$. Then $X\to\theta(t)$ and
$d/p\to D_*(t)>0$. For $k=h_{p,0}$ we have $k\circ\theta=g_p$
and $|R_k(y,a)-1/2|=O(p)$ uniformly for $y\in\R$, $a>0$, by
\eqref{ratio}. Double $d$ until $1\le 2^j d<2$.
Each doubling changes $\log Q_k(X,d)$ by $O(p)$, and
$j=O(\log(1/p))$. The locally uniform convergence in \eqref{dyadic}
at the final scale gives
\[
 Q_k(X,d)=Q_k(X,2^jd)\exp\!\big(O(p\log(1/p))\big)\longrightarrow1.
\]
Subtracting consecutive instances of \eqref{grid-sample} gives
\[
 \tau_{n+1}(p)-\tau_n(p)
 =\frac{pM_p}{\pi}Q_k(X,d)\frac{d}{p}
 \longrightarrow\frac{m_0}{\pi}D_*(t)=T'(t).
\]
\end{proof}
\section{Equality for the real-line \texorpdfstring{$L^1$}{L1} profile}\label{equality}

We identify the possible limits in Lemma~\ref{split} for $p=1$.
The interval assertion and uniqueness were announced in \cite{GT}.
We combine a displacement of the gap, inspired by \cite{AS,A,GT},
with a linear perturbation of the function. Its cost comes from the small
intervals on which the perturbation reverses the sign.

\subsection*{Evaluation and differentiation on the real line}
Use the Fourier convention of Section~\ref{compact},
$\widehat f(t)=\int_\R f(x)e^{2\pi ixt}\dd x$. The contour shift
there gives $\widehat f(t)=0$ for $|t|\ge1/2$. Fourier inversion
over this interval of length one gives $\|f\|_\infty\le\|f\|_1$.
The Bernstein bound and Cauchy's estimate on unit disks also give
$\|f'\|_\infty\le C\|f\|_\infty$.

For $S_t(x)=\sinc(\pi(x-t))$ the identity
$F_0=S_{1/2}+S_{-1/2}$ follows from \eqref{explicit} off the two
removable points. At either point the sum is one. Thus $F_0$ is
entire of type at most $\pi$, $F_0(0)=4/\pi$, $F_0'(0)=0$, and
$|F_0(x)|\le Cw(x)$ for $w(x)=(1+x^2)^{-1}$. For $t\in\R$ put
\[
 D_t(f)=C_0\int_\R |f(y)|w(y-t)\dd y .
\]
With a fixed sufficiently large $C_0$ we have
\[
 2|f(x)|\le D_t(f),\qquad |f'(x)|\le D_t(f)
 \qquad (|x-t|\le1/4).
\]
Indeed $G(z)=f(z/2)F_0(z/2-x)$ lies in $\PW^1$, and
$\|G\|_1\le C\int |f(y)|w(y-t)\dd y$ since
$w(y-x)\le 2w(y-t)$. The two sup norm estimates apply to $G$ at
$2x$, where $G(2x)=4f(x)/\pi$ and $G'(2x)=2f'(x)/\pi$.
Taking $t=x$ and integrating gives $f'\in L^1$ by Fubini.
Cauchy's estimate preserves the exponential type, so $f'\in\PW^1$.
We will also use division by a linear factor at a zero. The quotient
is entire by removability, and the reciprocal is bounded outside a
disk about the zero, which preserves both the type and integrability.

\begin{proposition}\label{unique}
For $s>0$ every maximizing pair of unit mass at length $s$ in $\PW^1$
is a translate of $(uF_s^\circ,I_s)$, $|u|=1$. The normalized
$F_s^\circ$ is unique, real, even, positive on $I_s$ and has only
simple real zeros.
\end{proposition}

\begin{proof}
Write $\alpha=\A_1(s)>0$. For $f\in\PW^1$ the projection
$f_\theta(x)=\Re(e^{-i\theta}f(x))$ extends to a function of the same
class by conjugate reflection. The identity
\[
 \int_{-\pi/2}^{\pi/2}|\Re(e^{-i\theta}z)|\dd\theta=2|z|
\]
shows by Fubini that for a maximizing pair $(f,E)$ the nonnegative
function $\alpha\|f_\theta\|_1-\int_E|f_\theta|$ has integral zero.
It is continuous by dominated convergence, hence vanishes everywhere.
At least one projection is nonzero. We first treat a real maximizer
$v$ on $E$, allowing arbitrary nonzero normalization.

\medskip
\noindent\emph{Endpoint tests.}
By the threshold argument of Lemma~\ref{split} we may take
$E=\{|v|>c\}$ with $c>0$. Since $v$ tends to zero on the real line,
$E$ is bounded and the level $|v|=c$ is finite by analyticity.
Unless $E$ is an interval up to null sets, there is a gap $[a,b]$,
$a<b$, with $|v|\le c$ throughout, strict inequality somewhere inside,
and intervals $(a-\eta,a)$ and $(b,b+\eta)$ in $E$ for some $\eta>0$.
Indeed a strict dip between two points of $E$ lies in such a gap,
and in the absence of a dip only finitely many level points can be
missing from the interval spanned by $E$.

Put $\sigma=\sgn v$. For real $h\in\PW^1$ the function
$\int_E|v+th|-\alpha\|v+th\|_1$ has a maximum at $t=0$.
The difference quotients of the integrands are bounded by $|h|$
and the zeros of $v$ are discrete. Thus
\begin{equation}\label{stationary}
 \int_E\sigma h=\alpha\int_\R\sigma h .
\end{equation}
Every nonzero real $h$ satisfying $\sigma h=|h|$ almost everywhere
therefore maximizes on the same set. At any two endpoints $a,b$
separating intervals in $E$ from intervals in its complement,
$|h(a)|=|h(b)|>0$ by the threshold property for $h$ and continuity.
In particular, if $|w|\le C|v|$ for a real $w\in\PW^1$, take
$h=v+\eps w$ with $0<\eps C<1$. The endpoint signs are unchanged,
so $w(a)/v(a)=w(b)/v(b)$.

The endpoint test excludes nonreal zeros. A nonreal
zero $z$ would allow the real and imaginary parts of $v(x)/(x-z)$
as directions $w$, both bounded in modulus by $|v(x)|/|\Im z|$.
Thus $(a-z)^{-1}=(b-z)^{-1}$, which is impossible. This argument
applies to the endpoints of a gap or of an optimizing interval.

Suppose first that there is a gap. At a multiple real zero $u$
write $v(x)=(x-u)^2q(x)$. Both $q$ and
$((x-u)^2+1+(x-u))q(x)$ belong to $\PW^1$ and have the sign of $v$
almost everywhere. The first has equal nonzero absolute values at
the two endpoints, giving $(a-u)^2=(b-u)^2$. The second then gives
$a-u=b-u$. This contradiction proves simplicity in the gap case.

\medskip
\noindent\emph{The poles in a gap.}
With the same gap, write $\lambda=v'/v$ off the zeros.
Hadamard factorization \cite{Levin}, applied after translation to
a nonzero value and normalization there, gives
\begin{equation}\label{concave}
 \lambda(x)-\lambda(y)=
 \sum_{v(u)=0}\left(\frac{1}{x-u}-\frac{1}{y-u}\right).
\end{equation}
The exponential factor and the constant terms of the logarithmic
derivatives cancel. The sum converges absolutely since the summands
are $O_{x,y}(|u|^{-2})$ at infinity and the function has order at most
one. For $x<y$ each zero outside $[x,y]$ contributes positively.
Thus $\log|v|$ is concave on every zero-free interval.
The set $J$ of zeros in $(a,b)$ is finite and nonempty, since otherwise
concavity would exclude the strict dip. Put
\[
 P(x)=\sum_{u\in J}\frac1{x-u},\qquad S(x)=-P'(x)=
 \sum_{u\in J}\frac1{(x-u)^2},\qquad M=\sum_{u\in J}|v'(u)|.
\]
Then $D=P(b)-P(a)>0$ and \eqref{concave} gives
$\lambda(a)-\lambda(b)\ge-D$.

For each $u\in J$ define $q_u(x)=v(x)/(x-u)$, with $q_u(u)=v'(u)$.
Almost everywhere $\sigma q_u'=\sgn(x-u)(|q_u|)'$.
Since $|q_u|$ is locally absolutely continuous and tends to zero
at both infinities, each ray from $u$ contributes $-|v'(u)|$ to the
integral of $\sigma q_u'$. Applying \eqref{stationary} to $q_u'$
and summing gives $\int_E(|v|P)'=-2\alpha M$.
Now $(|v|-c)_+P$, extended by zero near the poles, is locally
absolutely continuous with compact support. Its derivative equals
$\mathbf1_E((|v|P)'+cS)$ almost everywhere. Integration gives
\[
 2\alpha M=c\int_E S
 < c\int_{\R\setminus[a,b]}S=cD .
\]
Strictness follows because $S>0$ on the two rays and $E$ has finite
measure.

\medskip
\noindent\emph{Linear variation and displacement.}
Take $w=\sum_{u\in J}q_u$ and perturb to $v-tw$ for $t>0$.
Off $J$ the remainder after subtracting the linear term is
\[
 |v-tw|-|v|+t\sigma w=2|v|(tP-1)_+ .
\]
If $tP(x)>1$, some summand of $P(x)$ exceeds $1/(|J|t)$.
Thus $0<d=x-u<|J|t$ for some $u\in J$. Given $\eps>0$, for all
small $t$ and all such $u,d$ we have
$dP(u+d)\le1+\eps$ and $|v(u+d)|\le(|v'(u)|+\eps)d$.
The integral of the remainder is bounded by the sum of the areas of
the triangles $2(|v'(u)|+\eps)((1+\eps)t-d)_+$ on $d>0$.
Their areas are $(|v'(u)|+\eps)(1+\eps)^2t^2$. Letting $\eps$
decrease to zero gives
\[
 \limsup_{t\downarrow0}
 \frac{\|v-tw\|_1-\|v\|_1+t\int_\R\sigma w}{t^2}\le M .
\]

For $0<t<\min(\eta,b-a)$ replace $(b,b+t]$ in $E$ by $(a,a+t]$.
On the new set use $|v-tw|\ge L_t=|v|-t\sigma w$.
By optimality and \eqref{stationary},
\[
 \int_a^{a+t}L_t-\int_b^{b+t}L_t
 \le\alpha\left(\|v-tw\|_1-\|v\|_1+t\int_\R\sigma w\right).
\]
Near $z=a,b$ the sign is constant, $(|v|)'(z)=c\lambda(z)$ and
$\sigma(z)w(z)=cP(z)$. Therefore
\[
 \int_z^{z+t} L_t=ct+c\big(\lambda(z)/2-P(z)\big)t^2+o(t^2).
\]
Dividing the preceding inequality by $t^2$ and passing to the limit gives
\[
 cD/2\le c\big(\lambda(a)-\lambda(b)+2D\big)/2
 \le\alpha M<cD/2.
\]
This excludes the gap.

\medskip
\noindent\emph{Uniqueness by divided differences.}
Translate to $I_s=[l,r]$ and choose the positive sign there, possible
since $|v|\ge c$ on the closed interval. Suppose $|g|\le |v|$
for real $g\in\PW^1$. The endpoint test gives $g(l)=g(r)$ since
$v(l)=v(r)>0$. For any $y$ with $v(y)\ne0$ apply the same test to
\[
 q(x)=\frac{v(y)g(x)-g(y)v(x)}{x-y}.
\]
This quotient is bounded by a multiple of $|v|$ off a neighborhood of
$y$, and also near $y$ by removability and $v(y)\ne0$. Thus $q(l)=q(r)$.
The numerator takes equal values at the two endpoints, so
$(l-y)q(l)=(r-y)q(r)$ forces both to vanish. It follows that
$v(y)g(r)=g(y)v(r)$, also true when $v(y)=0$ by domination.

If $f,g$ are two normalized real optimizers positive on $I_s$, then
$\int_{I_s}|f+g|=2\alpha$. Optimality and the triangle inequality give
$\|f+g\|_1=2$, hence $|f+g|=|f|+|g|$ everywhere by continuity.
Apply the preceding argument with $v=f+g$ to get proportionality,
and then equality by normalization. Reflection gives evenness.

For this centered real optimizer, a multiple real zero $u$ would
give $v(x)=(x-u)^2q(x)$ with $q\in\PW^1$. The signs agree almost
everywhere, so \eqref{stationary} makes $q$ another optimizer on
$I_s$. The uniqueness just proved makes $q$ proportional to $v$.
In particular $q(l)=q(r)\ne0$, whence $(l-u)^2=(r-u)^2$ and $u=0$,
contrary to positivity. The nonreal-zero test above completes the
claim about zeros.

For a complex optimizer use the two projections at $\theta=\pm\pi/4$.
Each is a real multiple of the same centered optimizer after the common
translation, allowing the multiple zero. Their sum and difference give
$\sqrt2\Re f$ and $\sqrt2\Im f$, so $f$ is a complex multiple with
modulus one by normalization. Existence follows from Lemma~\ref{split}.
\end{proof}

If qualitative stability in Theorem~\ref{stability} failed, a sequence
with deficit tending to zero would stay a fixed distance from every
translated pair with every phase. Lemma~\ref{split} and
Proposition~\ref{unique} contradict this after undoing the translations.
For real $f$ one may replace any phase $u$ by the nearer sign $v$.
Indeed $|u-v|\le2|\Im u|$, and
$|\Im u|\,|F|\le|f-uF|$ for a real translate $F$ of the optimizer.
This changes the function error by a factor of at most three.

\begin{corollary}\label{fixedset}
For every $s>0$ there is $c_s>0$ such that for $|E|=s$,
\[
 \A_1(s)-\int_E|F_s^\circ|\ge c_s|E\triangle I_s|^2.
\]
\end{corollary}
\begin{proof}
Put $F=F_s^\circ$ and let $c$ be its endpoint level. By
\eqref{concave}, $\log F$ is concave on $I_s$. The threshold property
gives an interior point at which $\log F>\log c$. Joining this point to
the endpoints by chords and using $e^u\ge1+u$ gives
$F(x)-c\ge m_s\dist(x,\partial I_s)$ there for some $m_s>0$.
Let $d=|E\triangle I_s|$. At least $d/4$ of the missing length
$d/2$ in $I_s$ remains after deleting the two endpoint strips of
width $d/8$. Since $|F|\le c$ outside $I_s$, the loss is at least
$m_s d^2/32$.
\end{proof}

\section{Half mass and cancellation in the sampling expansion}

We first recover the half-mass value and optimizer of
\cite[Theorem 2]{MR}. Let $\sigma_0=\sgn F_0$. Apart from the
endpoints of $I$, we have $\sigma_0=2\mathbf1_I-\sgn(\cos\pi x)$.
For every real $f\in\PW^1$,
\[
 \int_\R f\sigma_0=2\int_I f .
\]
Indeed the polynomials $P_0(u)=u$,
$P_{j+1}(u)=(3P_j(u)-P_j(u)^3)/2$ are odd, bounded by one on
$[-1,1]$ and tend there to $\sgn u$. On $(0,1]$ this follows by
monotone iteration to the positive fixed point. Each $P_j(\cos\pi x)$
contains only odd multiples of the frequency $\pi$ in angular units.
All integrate to zero against $f$ by the Fourier support calculation,
including the band endpoints. Dominated convergence proves the identity.
Taking $f=F_0$ yields $\|F_0\|_1=2J_0>0$ and $\int_I F_*=1/2$.

If $f$ has constant sign on $I$, the identity gives
$\int_I|f|\le\int_{\R\setminus I}|f|$. For a nonzero real $f$ with
an interior zero $a$ of multiplicity $k$, replace the factor
$(z-a)^k$ by $(1/2-2az)^k$. The affine function is the chord of
$|x-a|$ on $I$. It strictly exceeds $|x-a|$ inside, while its
absolute value is at most $|x-a|$ outside, as follows by squaring
and subtracting. The replacement preserves $\PW^1$ and removes
the zero without creating another in $I$. It strictly increases the
inside integral and does not increase the outside integral.
Removing the finitely many interior zeros proves the same inequality
for all real $f$, strictly if an interior zero was present.
Translation and projection averaging give the half-mass bound for
complex functions on any unit interval. Proposition~\ref{unique} now
gives $\A_1(1)=1/2$ and $F_1^\circ=F_*$.

\begin{lemma}\label{linearest}
Let $f\in\PW^1$ be real, $\|f\|_1=1$, and
$\delta=1/2-\int_I f$. Then $\|f-F_*\|_1\le C\sqrt\delta$.
\end{lemma}
\begin{proof}
For $u_-=\max(0,-u)$ the sign identity gives
\begin{equation}\label{mismatch}
 \delta=\int_\R(f\sigma_0)_-,\qquad 0\le\delta\le1.
\end{equation}
Set $\Lambda=\Z+1/2$ and $\Lambda'=\Lambda\setminus\{-1/2,1/2\}$.
The estimates of Section~\ref{equality} give
\begin{equation}\label{sampling}
 2|g(t)|\le D_t(g),\qquad
 \sup_{|x-t|\le1/4}|g'(x)|\le D_t(g),\qquad
 \sum_{t\in\Lambda}D_t(g)\le C\|g\|_1 .
\end{equation}
The last bound follows by summing under the integral since
$\sum_{t\in\Lambda}w(y-t)$ is uniformly bounded.
For $t\in\Lambda'$ let $d_t=|f(t)|/(2D_t(f))\le1/4$.
When $d_t>0$, $f$ has fixed sign and $|f|\ge|f(t)|/2$ on the
interval of radius $d_t$ about $t$. The sign of $F_0$ changes at $t$
and is constant on each half of this interval. One half therefore
contributes at least $d_t|f(t)|/2$ to \eqref{mismatch}.
Disjointness gives
\begin{equation}\label{ws}
 \sum_{t\in\Lambda'}\frac{|f(t)|^2}{D_t(f)}\le4\delta .
\end{equation}

\medskip
\noindent\emph{Pairing the kernels.}
Use the absolutely convergent Fourier series of
$e^{-\pi i y}\widehat f(y)$ on $I$ from Section~\ref{compact},
with coefficients $f(k+1/2)$. Evaluation at $y=1/2$ gives
$\sum_{t\in\Lambda}(-1)^{t-1/2}f(t)=0$, and termwise inversion gives
$f(x)=\sum_{t\in\Lambda}f(t)S_t(x)$. Eliminating $f(1/2)$ yields
\begin{equation}\label{paired}
 f=f(-1/2)F_0+\sum_{t\in\Lambda'}f(t)P_t,\qquad
 P_t=S_t-(-1)^{t-1/2}S_{1/2}.
\end{equation}
For $R\ge1$ we have
\begin{equation}\label{cost}
 \int_{-R}^R|P_t|\le C\min\{\log(2+R),\log(2+|t|)\}.
\end{equation}
Indeed $|S_t(x)|\le2/(1+|x-t|)$ gives the first bound uniformly
in $t$. Apply it also on $[-2|t|,2|t|]$. On the remaining rays the
two sine numerators agree after the sign adjustment. Subtracting
the reciprocals gives $|P_t(x)|\le C|t|/x^2$, proving the second bound.

\medskip
\noindent\emph{Removing the logarithmic loss.}
If $\delta=0$, equations \eqref{ws} and \eqref{paired} force $f$
to be a multiple of $F_0$, and $\int_I f=1/2$ fixes the multiple.
Otherwise put $R=\delta^{-1/2}$, $D_*=\|f-F_*\|_1$ and
$\ell_t=\min\{\log(2/\delta),\log(2+|t|)\}$.
Since $\log(2+R)\le2\log(2/\delta)$, the right side of
\eqref{cost} is $O(\ell_t)$. Also $D_t(F_*)\le Cw(t)$.
Indeed $|F_*|\le Cw$ and the convolution of $w$ with itself is
bounded by $Cw$, by splitting at $|y|=|t|/2$. Subadditivity and
\eqref{sampling} now give
\[
 \sum_{\Lambda'}D_t(f)\ell_t^2
 \le C\sum_{\Lambda'} w(t)\log^2(2+|t|)
      +CD_*\log^2(2/\delta)
 \le C'(1+D_*\log^2(2/\delta)).
\]
Writing $a=2J_0 f(-1/2)$, we obtain from \eqref{paired},
\eqref{cost}, Cauchy--Schwarz and \eqref{ws}
\[
 H_R:=\int_{-R}^R|f-aF_*|
 \le C\sum_{\Lambda'}|f(t)|\ell_t
 \le C'\sqrt\delta\,(1+\sqrt{D_*}\log(2/\delta)).
\]
Since $\int_I F_*=1/2$, we have $|a-1|\le2(H_R+\delta)$, so
$\int_{-R}^R|f-F_*|\le3H_R+2\delta$. Equality of the two global
norms bounds the tail of $|f|$ by that of $|F_*|$ plus this local
error. Since $|F_*|\le Cw$, its tail integral is $O(1/R)$. Consequently
\[
 D_*\le C\sqrt\delta\,(1+\sqrt{D_*}\log(2/\delta)).
\]
Young's inequality bounds the mixed term by
$D_*/2+C'\delta\log^2(2/\delta)$. Boundedness of
$\sqrt\delta\log^2(2/\delta)$ on $(0,1]$ gives the result.
\end{proof}

\section{Moving sets, complex phases and sharpness}

\begin{proof}[Proof of \eqref{sq}]
It suffices to consider small deficits. For deficits bounded below
the two $L^1$ norms and the two set lengths are one, and
$\|h\|_2\le\|h\|_1$ for $h\in\PW^1$ by the sup norm estimate.
By qualitative stability we can first translate and rotate $f$
so that $\|f-F_*\|_1$ is as small as desired, translating $E$ along
with $f$. The estimates in Section~\ref{equality} give uniform
closeness of both functions and their first derivatives.

\medskip
\noindent\emph{Choice of center.}
Write $c=1/(2J_0)$, so $F_*=cF_0$. The sinc pair gives
$F_0'(-1/2)=1$, $F_0'(1/2)=-1$ and
\[
 |F_0(x)|=\frac{|\sinc(\pi y)|}{1+y},\qquad y=|x|-1/2.
\]
Fix $0<\rho<1/2$ small enough that $F_0$ is positive on the two
closed intervals of radius $\rho$ about $\pm1/2$, with derivative
at least $3/4$ on the left and at most $-3/4$ on the right.
For $y\ge\rho$ the displayed quotient is at most $1-\rho/8$.
For $y=-d\le-\rho$, $d\le1/2$, the bound
$\sinc(\pi d)\ge1-\pi^2d^2/6\ge1-7d/8$ makes it at least
$1+\rho/8$.

Take $\|f-F_*\|_\infty\le\eps\le c\rho/32$ with the preliminary
$L^1$ error sufficiently small. Then $g=|f|$ has slopes at least
$c/2$ on the left interval and at most $-c/2$ on the right,
by $g'=\Re(f'\overline f)/|f|$ there. On $[-\rho,\rho]$ the function
$g(a-1/2)-g(a+1/2)$ goes from negative to positive and has derivative
at least $c$. Its unique zero has $|a|\le2\eps/c$.
The common value $t$ lies between $g(-1/2)$ and $g(1/2)$, so
$|t-c|\le\eps$. The slope and gap estimates show that $\{g>t\}$
is the interior of $I_f=I+a$. For $0<\eta\le c\rho/32$ the band
$\{|g-t|<\eta\}$ lies within $2\eta/c$ of the two endpoints,
hence has measure at most $8\eta/c$.

Let $d=|E\triangle I_f|$ and $C_0=\max\{8/c,32/(c\rho)\}$.
The equal set lengths and the half-mass bound give
\[
 \delta\ge\int_{I_f}g-\int_E g
 =\int_{E\triangle I_f}|g-t|
 \ge\eta(d-C_0\eta).
\]
If $d>0$, take $\eta=d/(2C_0)$, allowed since $d\le2$.
Thus $d\le2\sqrt{C_0\delta}$, and $1/2-\int_{I_f}g\le\delta$.

\medskip
\noindent\emph{Choice of phase.}
Put $F=F_*(\cdot-a)$. By shrinking the preliminary error,
$|f-F|\le F/2$ on $I_f$, since $|a|\le2\eps/c$, $F_*$ has bounded
derivative and $\min_I F_*>0$. For the projections $f_\theta$ put
\[
 m_\theta=\|f_\theta\|_1,\qquad
 D_\theta=m_\theta/2-\int_{I_f}|f_\theta|\ge0.
\]
The projection identity gives
$\int_{-\pi/2}^{\pi/2}D_\theta\dd\theta\le2\delta$.
Averaging $D_\theta+D_{-\theta}$ over $[\pi/6,\pi/3]$ gives an angle
there with both deficits at most $24\delta/\pi$.
Both projections are nonnegative on $I_f$ because
$\cos\theta\ge1/2$. Applying Lemma~\ref{linearest} after translation
and normalization yields, for either sign,
\[
 \|f_{\pm\theta}-m_{\pm\theta}F\|_1
 \le C\sqrt{m_{\pm\theta}D_{\pm\theta}}\le C'\sqrt\delta .
\]
This also holds when the projection is zero.
Adding and subtracting these two estimates in the respective
coordinates, with $\sin\theta,\cos\theta\ge1/2$, gives
$\|f-zF\|_1\le C''\sqrt\delta$, where
\[
 z=\frac{m_\theta+m_{-\theta}}{2\cos\theta}
   +i\frac{m_\theta-m_{-\theta}}{2\sin\theta}.
\]
Since $\big||z|-1\big|\le\|f-zF\|_1$, replacing $z$ by a nearest
unit complex number costs at most this much again.
Undo the preliminary translation and rotation. For a real trace
we can now replace the resulting phase by a sign as in
Section~\ref{equality}. The $L^2$ bound follows by applying
$\|h\|_2\le\|h\|_1$ to the final residual. All set comparisons
are unchanged upon replacing a Lebesgue measurable set by an
almost everywhere equal Borel set.
\end{proof}

\begin{proof}[Optimality of the exponent]
For $0<r\le1/8$ take the even real perturbation
\[
 H(x)=F_0(x-1)+F_0(x+1),\qquad
 G_r=F_0+rH,\qquad N_r=\|G_r\|_1,\qquad f_r=G_r/N_r .
\]
Write $b=3/2$ and $c=1/(2J_0)$. Direct substitution gives
\[
 (x^2-b^2)H(x)=-2(x^2+3/4)F_0(x),\qquad
 G_r(\pm b)=r,\qquad G_r(0)\ge1.
\]
Thus $1\le N_r\le(1+2r)/c\le5/(4c)$ by evaluation at zero and
the triangle inequality. The sign of $G_r$ agrees with $F_0$
almost everywhere except possibly where $b\le|x|\le b+8r$.
Indeed the multiplier off $\pm b$ is
$1-2r-6r/(x^2-b^2)$, positive for $|x|<b$ and for $|x|>b+8r$.
As $|H|\le4$, the integrand $|G_r|-\sigma_0G_r$ is bounded by $8r$
on this exceptional set of length $16r$. The sign identity gives
\[
 0\le\delta_r=\tfrac12-\int_I|f_r|
 \le \frac{N_r-2\int_I G_r}{2N_r}\le64r^2 .
\]

For every $a\in\R$ and $|u|=1$ the $L^1$ error against
$uF_*(\cdot-a)$ dominates the error at each real point.
If $|a|\ge1$, the value at zero of $f_r$ is at least $4c/5$
whereas $|F_*(-a)|\le2c/3$ by the sinc formula.
If $|a|<1$, the two denominators in \eqref{explicit} at
$b-a$ and $-b-a$ are positive and their cosine numerators are
opposites. Thus at least one of the two real parts of
$uF_*(\pm b-a)$ is nonpositive, while both samples of $f_r$ are
$r/N_r\ge4cr/5$. In either case the error is at least $cr/2$.
The deficit is positive by Proposition~\ref{unique}, and
$r^{2\beta}=o(r)$ for every $\beta>1/2$. This proves sharpness
already on the fixed observation interval.
\end{proof}

For type $\sigma>0$ the half-mass length is $\pi/\sigma$.
The dilation $f(x)\mapsto(\sigma/\pi)f(\sigma x/\pi)$ preserves
the $L^1$ error and multiplies the $L^2$ and set errors in
\eqref{sq} by $\sqrt{\sigma/\pi}$ and $\pi/\sigma$, respectively.
A quantitative rate for the joint distance at other lengths remains
open in this argument.
\section*{Formalization and methodology}
The ancillary Lean~4 project uses the
\href{https://github.com/joaquimortega/PaleyWienerExtremals/tree/de8e6c2a6c06b60f68bc141cea07a35edd74c654}{formalization at revision \texttt{de8e6c2}} of \cite{ORS}.
In particular, \texttt{FixedFacts.lean} obtains the extremizer, the
increasing zero list, the positive Fourier representation and the forward
conformal correspondence for the original variational problem.
The present project constructs the limiting domain and its normalization.
The table gives the formal counterparts of the numbered results.
Names are relative to \texttt{PW.Answer} except that
$\mathsf{F}$ denotes \texttt{PW.LargeZero.Family}.
The file \texttt{All.lean} gives the main statements and axiom reports.

\begin{center}
\small
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}ll@{}}
\hline
Result & Lean declarations\\
\hline
Theorem~\ref{short} & \texttt{expansion}, \texttt{near\_extremizers}\\
Theorem~\ref{large} & \texttt{large\_exponents}\\
Theorem~\ref{small} & \texttt{small\_exponents}, \texttt{conformal\_map}\\
Theorem~\ref{stability} & \texttt{all\_lengths\_closed}, \texttt{unit\_deficit}, \texttt{optimal\_exponent}\\
Lemma~\ref{split} & \texttt{compactness\_all}\\
Corollary~\ref{displace} & \texttt{expansion}\\
Lemma~\ref{lap} & $\mathsf{F}$.\texttt{central\_lower}, $\mathsf{F}$.\texttt{central}\\
Lemma~\ref{peaks} & $\mathsf{F}$.\texttt{lower\_estimate}, $\mathsf{F}$.\texttt{cell\_limit}\\
Corollary~\ref{cellmass} & \texttt{distribution}, \texttt{individual\_and\_total}\\
Proposition~\ref{spectral} & \texttt{spectral\_law}, \texttt{vague\_law}\\
Proposition~\ref{elementary} & \texttt{elementary\_bounds}, \texttt{improved\_upper}, \texttt{reciprocal\_bound}\\
Corollary~\ref{spacing} & \texttt{spacing}, \texttt{conformal\_map}\\
Proposition~\ref{unique} & \texttt{all\_lengths\_closed}\\
Corollary~\ref{fixedset} & \texttt{all\_lengths\_closed}, \texttt{joint\_stability\_and\_margin}\\
Lemma~\ref{linearest} & \texttt{linear\_estimate}, \texttt{half\_normalization}\\
\hline
\end{tabular}
\end{center}

For Conjecture~9.10, \texttt{PW.Opening.limiting\_domain} supplies a
chart. The theorem \texttt{uniformized\_grid} treats any such chart,
and \texttt{conformal\_map} combines the two results. The closed theorem
\texttt{conjecture\_9\_10\_via\_conformal\_map} in
\texttt{ConformalEndpoints.lean} includes existence, independence
of the normalized value and both limits for $\inf Z_p$.
The separate proof in \texttt{Answer.lean} compares two positive
parameters. Both proofs use the leading Fourier estimate at infinity.

Lean~4.36.0 checked the formal statements. All 285 project modules
passed kernel replay relative to their imports. The only axioms
reported were propositional extensionality, classical choice and
quotient soundness. The correspondence between the mathematical
text and the Lean statements is a separate editorial check.

\subsection*{Use of AI}
Both preliminary notes were AI-assisted. The note on zeros reports
preliminary checks with Gemini Neon. OpenAI Codex (GPT-6) was used
to search the literature, develop and check proofs, write the
manuscript, and construct, compile and audit the Lean formalization.
Its mathematical work included the constrained cubic term, the
finite cardinal comparison, the limiting conformal chart, boundary
spacing, gap variation and the paired sampling estimates.

\end{document}